%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usetikzlibrary{positioning,arrows.meta,calc}
\input{glyphtounicode}
\definecolor{blueink}{HTML}{143C62}
\definecolor{accent}{HTML}{006F63}
\definecolor{rust}{HTML}{A13D22}
\usepackage[colorlinks=true,linkcolor=blueink,citecolor=blueink,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={A complexity dichotomy for computing clique-width},
  pdfauthor={Jakub Balab\'an},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cw}{\operatorname{cw}}
\newcommand{\rw}{\operatorname{rw}}
\newcommand{\partprob}{\textnormal{\textsc{Unary 3-Partition}}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\one}{\mathbf 1}
\newcommand{\im}{\operatorname{im}}
\newcommand{\R}{\mathsf R}
\newcommand{\B}{\mathsf B}
\newcommand{\C}{\mathsf C}
\newcommand{\D}{\mathsf D}
\newcommand{\E}{\mathsf E}
\newcommand{\W}{\mathsf W}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\role}{\rho}
\newcommand{\res}{\operatorname{res}}
\newcommand{\cmark}{\mathcal K}
\newcommand{\unit}{\mathsf U}
\newcommand{\itemgraph}{\mathsf I}
\title{\bfseries A complexity dichotomy for computing clique-width}
\author{Jakub Balab\'an\\[3pt]
\small Faculty of Informatics, Masaryk University, Brno, Czechia\\
\small\href{mailto:jakbal@mail.muni.cz}{\texttt{jakbal@mail.muni.cz}}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The clique-width of a graph is the minimum number of labels needed
to build it from single labeled vertices by disjoint unions, relabelings,
and adding all edges between two distinct label classes.
Szeider showed that for each fixed $1\le k\le6$, one can decide in
almost-linear time whether a graph has clique-width at most $k$ and,
if so, construct a $k$-expression in cubic time. His proof establishes
the existence of finite automata but leaves their transition and
acceptance tables unspecified. The author and, independently, Koana
and Kumabe established para-NP-hardness by proving NP-completeness
for $k=92$ and for every fixed $k\ge10$, respectively.
Kwon and Lee proved NP-completeness for every fixed $k\ge7$.

We give a different proof of NP-completeness for every fixed $k\ge7$,
even when the input includes a $(k+1)$-expression for the graph.
For each $1\le k\le6$ we give an explicit polynomial-time algorithm
for both recognition and expression construction. It works directly
on the graph by identifying pieces that can be deleted and later
reinserted into an expression. At seven labels, this deletion rule
can fail even for arbitrarily many identical three-vertex paths.
We use this obstruction to encode a packing problem on binary trees
and to prove that Szeider's equivalence relation has infinite index
at width seven with just three interface colors.
\end{abstract}

\section{Introduction}

How much can the cost of recognizing a graph class change when we
allow just one more label in its construction? A $k$-expression builds
a graph from individually labeled vertices using disjoint union,
the addition of all edges between two distinct labels, and the
replacement of one label by another. Its labels belong to
$[k]=\{1,\ldots,k\}$. The \emph{clique-width} $\cw(G)$ is the smallest
number of labels sufficient to build $G$ when we disregard the final
labels~\cite{CO}. We work with finite simple undirected graphs and set
$\cw(\varnothing)=0$.

For a fixed positive integer $k$ the recognition problem asks, on input
$G$, whether $\cw(G)\le k$. We obtain the following two results.

\begin{theorem}\label{main}
For every $k\in\{1,\ldots,6\}$ there is an explicit polynomial-time
algorithm that decides whether $\cw(G)\le k$ and, if so, constructs
a $k$-expression for $G$.
\end{theorem}

\begin{theorem}\label{th:main}
For every fixed integer $k\ge7$, deciding whether $\cw(G)\le k$ is
NP-complete. This remains true if the input includes a
$(k+1)$-expression for $G$.
\end{theorem}

\input{introduction}
\input{expressions}
\input{algorithm}
\input{insertion}
\input{recursion}
\input{tree}
\input{splits}
\input{packing}
\input{ordinary}

\input{consequences}

\input{references}
\end{document}

%% file: introduction.tex
The distinction between the bounds six and seven already occurs in
Szeider's work on finite index~\cite{S}. Give each vertex of a
partial graph one of $\ell$ colors, which we call \emph{interface
colors} to distinguish them from the $k$ labels of an expression. A
completion adds a disjoint graph and specifies, for each color, the
common neighborhood of its vertices in the added graph. Two partial
graphs are equivalent if every completion gives the same answer to the
recognition problem after we forget the colors. Write
$\mathrm{FI}(k,\ell)$ for the assertion that this equivalence has
finitely many classes. Szeider proves $\mathrm{FI}(k,\ell)$ for
$1\le k\le6$ and every $\ell$. He disproves $\mathrm{FI}(7,4)$
and asks about two and three colors. Our reduction gives a negative
answer for three colors (Corollary~\ref{cor:index}). Infinite index
rules out the finite automaton approach but leaves open the possibility
of a different polynomial-time algorithm. Theorem~\ref{th:main}
excludes this possibility unless $\mathrm{P}=\mathrm{NP}$.

\paragraph{What is explicit in Theorem~\ref{main}.}
Szeider~\cite[Corollary~3 and Proposition~A]{S} obtains an
$O_k(n^{1+o(1)})+O(m)$ decision algorithm and an $O_k(n^3)$
construction algorithm for graphs with $n$ vertices and $m$ edges.
His proof establishes the existence of the requisite automata. He
explains how one could in principle find their tables by finite search
and leaves the tables unspecified.
We give a direct algorithm in which every state, transition and
recursive query is specified. In particular, we can decide which
pieces to delete on the given input without first determining the
equivalence classes of partial graphs. Our running time has a much
larger exponent. Even the constants in our deletion rule are too
large for practical use.

\paragraph{Earlier hardness results.}
When the input includes the bound $k$, recognition is NP-complete
by a result of Fellows, Rosamond, Rotics and Szeider~\cite{FRRS}.
They asked whether polynomial time was possible for each fixed bound.
Bonnet~\cite{Bonnet} proved that even approximating clique-width
within any fixed constant factor is NP-hard. Both reductions use
bounds that grow with the input.

Para-NP-hardness of clique-width recognition parameterized by $k$ was
established independently by the author~\cite{Balaban} and by
Tomohiro Koana and Soh Kumabe~\cite{KK}. The author proved NP-completeness at $k=92$.
Koana and Kumabe proved it for every fixed $k\ge10$, even for prime
graphs given with an expression using one additional label.
A graph is prime if every proper subset of at least two vertices
has an outside vertex with both a neighbor and a nonneighbor in it.

Kwon and Lee~\cite[Theorem~1.1]{KL} obtained the same result as
Theorem~\ref{th:main}, including hardness when a $(k+1)$-expression
is supplied. Their reduction starts from \textsc{3-Dimensional Matching}
and asks whether one rooted tree refines another. Our reduction starts
from \partprob{} and treats seven labels first. We use Szeider's
lift~\cite[Proposition~4]{S} for the larger bounds.

\paragraph{Other recognition algorithms.}
One label suffices precisely for edgeless graphs. At most two labels
characterize the cographs~\cite{CO}, which admit linear-time
recognition~\cite{CPS}. Corneil, Habib, Lanlignel, Reed and
Rotics~\cite{CHLRR} gave a polynomial-time algorithm for three labels.
On graphs of bounded
treewidth, Espelage, Gurski and Wanke~\cite{EGW} obtained linear time
for every fixed $k$.

Another way to approach recognition is to construct a wider expression
first. Oum and Seymour~\cite{OS} relate clique-width to rank-width by
\[
             \rw(G)\le\cw(G)\le 2^{\rw(G)+1}-1 .
\]
For fixed $k$, the rank-width algorithm of Korhonen and
Soko\l{}owski~\cite{KS} can, in almost-linear time, certify
$\rw(G)>k$ or supply an expression using at most $2^{k+1}-1$ labels.
Szeider uses such an expression as input to his decision automaton.
Theorem~\ref{th:main} shows that already a single excess label leaves
an NP-complete problem for every fixed $k\ge7$.

\subsection{How the two proofs fit together}

The vertices of a subexpression have at most $k$ distinct neighborhoods
outside it. A dynamic program can exploit this observation
if there are few possible vertex sets. There may be exponentially many.
For example, every nonempty subset of an edgeless graph
qualifies. We describe all possible sets by polynomially many systems
of implications. When a system has too many solutions, it exhibits many
disjoint pieces with the same pattern of adjacencies to one another and
to the rest of the graph. The pieces themselves can be quite different.

For each piece we solve a bounded family of smaller recognition
problems. The answers describe how the piece can be built in the
presence of already occupied labels. If many pieces agree on all
answers, we delete one. To justify this step, we have to insert the
deleted piece into an expression for the remaining graph, even if
the other pieces were built a few vertices at a time. We find a path
in the expression tree and repeat the construction of one piece
while treating the rest of the graph as a set of occupied labels.
Sections~\ref{sec:dp}--\ref{sec:time} give the algorithm and proof.

The tight case at six labels explains the choice of gadget for seven.
Five labels can already be occupied on the path when an entire piece
enters through the other operand of a union. We show that in the
remaining difficult case the piece needs only two output classes.
An edge internal to the piece then tells us where to recover two
labels \emph{inside that operand}. At seven labels a piece may need
three outputs. The same argument still guarantees only two free labels.

We exploit this shortage in Sections~\ref{sec:tree}--\ref{sec:packing}.
A graph with six prescribed output classes represents a rooted binary
tree. Disjoint paths on three vertices use three of the outputs.
We arrange that there is room for exactly one path per leaf. We then
connect paths into larger items so that several items must separate
along the branches of the tree, whereas a single item can distribute
its paths among all the leaves below it. This asymmetry lets us encode
\partprob.

Both reductions use a packing problem on binary trees.
When the tree to be refined has height two, Kwon and Lee~\cite{KL}
ask whether the leaves of a binary tree can be partitioned into
sets of prescribed sizes, each consisting of all leaves below some
node. In our construction with triple trees, the item sizes sum to the number of leaves,
so our packing problem imposes the same condition. The proofs
extract this partition differently. Kwon and Lee locate each arm
at the lowest expression node containing it and show that distinct
arms determine distinct leaves. We work down from the root, using
the last union to force a split of the collection of items between
the two children whenever at least two items remain.

Both the author's earlier reduction and that of Koana and Kumabe organize the
units of the input along a path in an expression. Here the packing
itself takes place in a branching tree. We use a path for a different
purpose in Section~\ref{sec:ordinary}, where we force the prescribed
outputs in an ordinary graph. We adapt the two sequences of witnesses
and the obstruction to merging labels from Szeider's construction
at seven~\cite[Section~6 and supplement]{S}. A five-cycle prevents a
premature merger. Section~\ref{sec:end} returns to the deletion rule
and gives an explicit family on which it fails.

\paragraph{Use of AI.}
OpenAI's ChatGPT and Codex were used to develop the proofs and draft
the manuscript.

%% file: expressions.tex
\section{Expressions and their vertex sets}\label{sec:prelim}

We identify the leaves of an expression with the vertices they create.
Each node represents the vertices below it. A binary node takes a
disjoint union, keeping the labels in both operands. A unary node
either joins two distinct labels by adding all missing edges between
them or changes every occurrence of one label to another. At a union
we always count labels immediately after the union, before any
subsequent label changes. We say that a vertex \emph{sees} another
vertex if they are adjacent in the target graph and \emph{misses} it
otherwise.

We can permute labels at the output of a subexpression by applying
that permutation throughout it. More generally, to apply a map on
the occupied labels, first merge each fiber into one of its members
and then permute the surviving labels. Restricting to an induced
subgraph is also allowed. Keep the corresponding leaves, suppress
empty operands and carry out the same operations on the remaining
vertices. We allow an empty expression for the empty graph.

\begin{observation}\label{obs:labels}
Suppose an expression for $G$ has a node with vertex set $X$.
\begin{enumerate}
\item Two vertices of $X$ with the same label have the same neighbors
outside $X$ and the same final label.
\item At a union, every edge of $G$ between its operands has endpoints
on distinct labels. The entire two classes at the union are complete
to one another in $G$.
\item We can construct $G[X]$ with the labels at the node. In fact,
we can arrange that after each union we join exactly the pairs of
labels required by edges between its operands, and carry out no
other joins.
\end{enumerate}
\end{observation}
\begin{proof}
Vertices sharing a label stay together. Any edge between operands
must be added above their union, so the join adding it acts on all
members of their two classes at the union. This proves the first
two assertions. For the third, keep the label changes and process
unions from the leaves upwards. When we reach a union the two
operands already induce their target graphs. The joins required by
the second assertion complete the new induced graph and add no
unwanted edges.
\end{proof}

We use this normal form throughout. We count a union and its required
joins as one step, followed by any changes of labels. On a path from
a leaf towards the root the input from the path child is called the
\emph{prefix}. At a union the vertices of the other operand are the
\emph{arrivals}. Every join at this step is forced by a pair consisting
of an arrival and a vertex of the prefix. This last property matters
when we modify an expression and keep the operations above a cut.

%% file: algorithm.tex
\section{The recursive instances}\label{sec:dp}

We now fix $2\le k\le6$. For $k=1$ the edgeless graphs are recognized
directly, and the disjoint union of their vertices is a witness.
For larger bounds the algorithm will sometimes have to build part of
a graph around a set of markers representing classes of vertices that
have already been built. The following extension of the input lets us
use the same algorithm for these tests and for recognition.

\subsection{The dynamic program}
In our recursive problem the input is a simple graph $G$, partitioned
into \emph{atoms} of at most $k$ vertices. At most one atom may have more than one vertex. Each atom is treated as one indivisible leaf that supplies its
induced graph with distinct labels in any order. Such a graph can
itself be built by creating each vertex on its own label and joining
the pairs corresponding to edges.
Every vertex $v$ has a list $L(v)\subseteq[k]$ of permitted final labels.
We can also prescribe a set $Q$ of unordered pairs of distinct final
labels that must be complete to each other in $G$. A pair involving an
empty label class counts as complete. The instance is \emph{feasible}
if a $k$-expression with these atom leaves builds $G$ and satisfies
the lists and $Q$ at its root. Ordinary recognition uses singleton
atoms, full lists and $Q=\varnothing$. Deleting whole atoms preserves
feasibility, by restriction of expressions.
The three assertions of Observation~\ref{obs:labels} apply above the
atom leaves without change.

For a union $X$ of atoms, let $r(X)$ count the distinct rows
$N(v)\setminus X$, $v\in X$. Each node of an expression has $r(X)\le k$,
since equal labels never separate. Write $\mathcal X$ for all nonempty
unions of atoms satisfying this bound.

\begin{lemma}\label{dp}
Given $\mathcal X$, the recursive problem can be solved in time polynomial
in $n+|\mathcal X|$, where $n=|V(G)|$.
\end{lemma}
\begin{proof}
At $X$ store states for expressions producing exactly $G[X]$.
For every used label record its external row and the intersection of its
vertices' lists. Also record which pairs of used labels are complete in
$G[X]$. There are constantly many states per $X$. Do not require
distinct labels to have different external rows. Initialize the table
at each atom with all injective assignments of labels to its vertices.
Process sets in increasing order of size.

Consider a disjoint union $X=Y\cup Z$ of two table sets. A label in $Y$
and a label in $Z$ have uniform adjacency to one another in $G$, determined
by the two rows. Indeed, the row on either side is constant on the other
label class by equality of the rows there. To evaluate it one can use any
vertex of $Z$ with the specified row into $V(G)\setminus Z$.
Require coincident labels to have equal rows outside $X$ and no edges
across the union within that label. For every required cross edge its
two labels must form a complete pair on \emph{all} of $X$. Test this by
the stored bits and the cross adjacencies. These conditions suffice by
joining the indicated pairs. Intersect the lists for each common
label. A pair of labels is complete precisely when it is complete in
both operands and in both directions across them, with a missing
class imposing no condition.

At each set, including an atom, close the table under label permutations
and mergers. A merger intersects the lists and takes the conjunction
of the two completeness bits towards each other class. Merge only
classes with equal external rows. At the root require each label to
belong to its stored intersection and every pair in $Q$ to be complete.
Accept the empty graph separately with the usual empty
expression convention.

Conversely, normalize a feasible expression by
Observation~\ref{obs:labels}. Its unions pass the stated test, so
induction on the expression places its root state in the table.
There are at most $|\mathcal X|^2$ pairs of sets to try. Storing
predecessors for each newly reached state gives an expression on
acceptance.
\end{proof}

\subsection{Enumerating cuts or finding repeated pieces}\label{sec:cuts}
Use a constant-size description of a cut. Guess $a_1,\dots,a_r$ in
$X$, one for each distinct row, $1\le r\le k$. Guess at most $\binom{k}{2}$ vertices
$D$ outside $X$, distinguishing those rows (one witness per pair).
Discard guesses with coincident row patterns on $D$. A vertex $x$ on
the inside must match exactly one $a_i$ on $D$, which determines its
index $i(x)$. Force unmatched vertices outside. Put
$S(y)=\{i:a_i y\in E(G)\}$. For distinct vertices put the implication
\[
 x\in X\ \Longrightarrow\ y\in X
 \qquad\text{if}\qquad
 \adj(x,y)\ne\one[i(x)\in S(y)] .
\]
Here $\adj$ is the edge indicator and $x$ must have an index.
Equate membership within each atom by two-way implications. Force the
guessed sides of the witnesses. These conditions are necessary and
sufficient, since every selected vertex then has the correct row on
every unselected vertex. There are polynomially many guesses. Allow
$D=\varnothing$ for $r=1$.

Propagate forced inclusions forward and forced exclusions backward,
discarding contradictions. On the remaining vertices contract strongly
connected components (SCCs). Order the SCCs by $C\le B$ if $B$ implies
$C$ by a path. Solutions are precisely the ideals, together with the
forced inclusions. In particular any two incomparable components can be
separated in either direction.

A free vertex has signature $\lambda=(i,S)$ given by its index and
its set above, from a universe of size at most $k2^k$. The signature
set of an SCC is the set of signatures present, ignoring multiplicity.
Signatures $(i,S),(j,T)$ are compatible if
$\one[i\in T]=\one[j\in S]$. Incompatible signatures in distinct SCCs
force comparability. For compatible signatures in distinct SCCs the
adjacency must be their common bit, since a mismatch gives both
implications.

\begin{lemma}\label{arms}
An antichain of at least two SCCs with the same signature set $F$ has
the following properties. Denote these SCCs by $A_1,\dots,A_m$ and call
them \emph{arms}. Call the signature of a vertex in an arm its \emph{type}. Write $Z$ for the remaining vertices.
\begin{enumerate}
\item Every arm is a union of atoms and realizes every type $\lambda\in F$.
Between arms, adjacency is given by a symmetric binary matrix $H$ on $F$,
with diagonal allowed.
\item Each $z\in Z$ sees vertices of a fixed type in every arm identically.
Different types are distinguished by vertices of $Z$.
\item In each arm the graph obtained by connecting vertices of a common
atom and connecting distinct $x,y$ whenever
$\adj(x,y)\ne H_{\lambda(x)\lambda(y)}$ is connected.
\end{enumerate}
\end{lemma}
\begin{proof}
All pairs of signatures in $F$ are compatible by comparing two arms,
which gives $H$. Within an arm the only implication edges are atom
equations and mismatches with $H$, both bidirectional. Paths witnessing
strong connectivity stay in the SCC.

For a forced vertex one can place each arm on the opposite side.
A forced outside vertex $z$ then sees type $(i,S)$ according to
$i\in S(z)$, and a forced inside vertex $z$ sees it according to
$i(z)\in S$.
For a free outside vertex compatible with all of $F$, the common-bit
rule applies. Otherwise its SCC is comparable to every arm, and is on
the same side of all of them in the order by the antichain property.
Separate it from each arm in the possible direction. The cut rule gives
the same adjacency for each occurrence of a type. Finally $D$ distinguishes
indices and the $a_i$ distinguish different $S$'s. All these witnesses
are forced, hence outside the arms.
\end{proof}

\begin{lemma}\label{count}
Fix a constant $M\ge2$. In polynomial time one can either find $M$
arms as in Lemma~\ref{arms} with sizes in a single interval
$[2^b,2^{b+1})$, or list $\mathcal X$ in polynomial time.
\end{lemma}
\begin{proof}
For each guess and each signature set $F$, incomparable SCCs $B,C$
of signature set $F$ have the same strict predecessors and successors.
Indeed a direct implication to a distinct SCC comes from an incompatible
pair, so the other SCC is comparable with both $B$ and $C$ in the same
direction. Follow the first edge of any path, or the last edge for
an incoming path. Thus among SCCs of signature set $F$, incomparability
together with equality is an equivalence relation, and the classes
are totally ordered. Compute these classes by reachability.

If no class has $M$ members in one size interval, every class has at
most $(M-1)(1+\lfloor\log_2 n\rfloor)$ members. An ideal on each such
chain of classes consists of full initial classes and a subset of at
most one further class. Enumerate these possibilities independently for
each $F$ and check the implications. Both the number of signature sets
and $M$ are constants for fixed $k$, so the product is polynomial.
\end{proof}

\subsection{Tests on a single arm}\label{sec:tests}
Call an arm \emph{ordinary} if all its atoms are singletons.
We select only ordinary arms, leaving any exceptional atom outside.
To obtain $M$ ordinary arms apply Lemma~\ref{count} with $M+1$
and omit an arm meeting the exceptional atom if necessary.
We call a pair of distinct vertices in one arm a \emph{defect}
if its adjacency differs from the corresponding entry of $H$.
In particular, the graph of defects alone is connected in each
selected arm.

We use only the three conclusions of Lemma~\ref{arms} and ordinariness, keeping
distinguishing witnesses in $Z$ throughout a deletion. Write $f=|F|$.
For each arm $A$ take the vector of answers to the following tests.
Call it the \emph{profile} of $A$.
\begin{itemize}
\item For $c\in[k]$, can $A$ alone be built with every vertex ending
in $c$, respecting the original lists, with no required complete pairs?
\item \emph{Isolated-arm tests.} Choose $g:[k]\to[k]$ and subsets
$D_\lambda\subseteq[k]$. Build $A$ alone with final lists
$\{a\in D_{\lambda(x)}:g(a)\in L(x)\}$ at vertices $x$ and no required
complete pairs. This records which groups can be used as output
labels before the arm is added to a larger expression.
\item Choose $1\le q\le k$ and a simple graph $K$ on $[q]$. Add to
$A$ one new atom with markers $m_1,\ldots,m_q$ inducing $K$.
Choose an arbitrary binary matrix $P$ on $F\times[q]$ for adjacency
from each type to each marker. Marker $m_j$ must finish in label $j$.
Choose any map $g:[q]\to[k]$ and subsets $D_\lambda\subseteq[q]$.
For $x\in A$ prescribe the final list
\[
 \{j\in D_{\lambda(x)}:g(j)\in L(x)\}.
\]
Require all the pairs in $E(K)$ to be complete at the end.
\end{itemize}
In every case these are instances of the same recursive problem.
Only the new marker atom may have more than one vertex.
No vertices outside the tested arm are carried into a test.
The parameters of each test range over a set of constant size.
The role of $g$ is to translate local labels to the final labels in the
original expression.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\lab in {0/1,1.8/2,3.6/3}{
\draw[blueink,rounded corners] (\x-.6,-.4) rectangle (\x+.6,.4);
\foreach \d in {-.32,0,.32}\fill[blueink](\x+\d,0)circle(2pt);
\node at (\x,-.75){$B_{\lab}$};
\node[circle,draw=blueink] (m\lab) at (\x+8,0){$m_{\lab}$};}
\draw[very thick,accent](.6,0)--(1.2,0);
\draw[very thick,accent](m1)--(m2);
\draw[->,blueink,thick](4.55,0)--node[above]{contract}(7.15,0);
\node[draw=accent,rounded corners] (a) at (9.8,1.35){arm $A$};
\draw[dashed,accent](a)--(m1) (a)--(m3);
\end{tikzpicture}

\caption{A marker stands for a whole label class. The solid link records
a complete pair. Dashed links illustrate the adjacency of one arm type.}\label{fig:markers}
\end{figure}
\paragraph{Using a test.}
At a cut of an expression path suppose a built prefix has nonempty
classes $B_1,\ldots,B_q$ (Figure~\ref{fig:markers}). We may take the prefix to induce its full
target graph. Let $K$ record \emph{all} complete pairs of these classes.
Suppose the desired adjacency of a new arm to them is $P$.
Suppose also that, for each allowed destination $j$ of a type, that
type must see every vertex still to be added exactly as a member of
$B_j$ does. Set $g(j)$ equal to the eventual label of $B_j$.
A positive test permits inserting the arm at this cut. Substitute
the entire prefix for the marker atom and then follow the old suffix.
The marker labels stay distinct from each other throughout their
common path, since they finish distinct. Joins between markers are
safe by $K$, and joins involving new vertices respect $P$. The complete
pairs required at the end of the test ensure that every future join
between old classes is still legal, as is the original final condition
$Q$. Future vertices see the prescribed rows. No condition is needed
on edges inside a marker class, since no join separates its members.

%% file: insertion.tex
\section{Reinserting a deleted arm}\label{sec:insert}
\begin{lemma}[Insertion]\label{insert}
For $2\le k\le6$ there is a computable constant $N=N(k)$ with the
following property. Suppose at least $N$ ordinary arms of one profile are present
in a feasible instance. A further ordinary arm of the same profile can be
inserted if the enlarged family satisfies the three conclusions
of Lemma~\ref{arms} with the same type set $F$ of size at most
$k2^k$, matrix $H$, and outside adjacencies. The distinguishing
witnesses must remain outside the family. We require only these
structural conditions on the arms, regardless of how they were found.
\end{lemma}

The proof occupies this section and Section~\ref{sec:obstacle}.
We first locate two arms that enter along the same path and eventually
use the same classes. We then look for a cut at which a marker test
permits insertion. The last case will require working inside one of
the operands of a union.

Fix an expression of the smaller instance in the normal form of
Observation~\ref{obs:labels}. Write $X_v$ for the vertex set below
node $v$. Call the new arm $A^*$.

\subsection{Many disjoint intervals on a single path}
At a node of the expression
at most $kf$ arms can have vertices both inside and outside the node.
Indeed each split arm has a crossing defect by connectivity and
indivisibility of atoms. Pick its inside endpoint. Two chosen endpoints
of the same type and label would be distinguished by the outside
endpoint of one of their defects, which is impossible.

Count only the designated equal-profile arms, and let $w(v)$ count
those wholly below a node $v$. At a binary union with children $u,u'$,
\[
 w(v)\le w(u)+w(u')+kf.
\]
Follow a child of largest weight from the root to a leaf. In the
reverse direction the weights start at most one and increase to at
least $N$, with each step at most doubling the weight and adding $kf$.
Mark a first point at the leaf and then mark the first point after
each increase of at least $kf+1$ over the last marked weight. Between
successive marks an entire designated arm enters, since at most $kf$
newly completed arms could meet the earlier prefix. The number of
marks can be made arbitrarily large by a constant choice of $N$.
Indeed a next marked weight is at most twice the previous one plus
$3kf$, and the final remainder is at most $kf$.

\subsection{Stabilizing the labels}
A point is a node on this upward path. Prefixes are nested.
For points $s<t$ the labels at $s$ map to labels at $t$ by following
their vertices, since label classes cannot split. Color the ordered
pair by this map, the occupied labels at the two points and the
matrices of complete pairs of these classes in their target induced
graphs. There are constantly many colors. The elementary Ramsey
argument in Section~\ref{sec:constants} selects as many marked
points as we need with a common pair color. Each gap still contains
a whole designated arm. Comparing three selected points shows that
the occupied label sets and completeness matrices agree at both
ends of every pair. The common map $\pi$ on this label set satisfies
$\pi\circ\pi=\pi$ by composition through the middle point.
Put $p=|\im\pi|$.

After the first selected point, follow the $p$ labels in the image.
They remain distinct, for at the selected points they map identically
to themselves. Call their growing classes $U_1,\ldots,U_p$, using
names that follow the classes through renamings. Write $U_i(s)$
for the set of vertices in class $i$ at point $s$. Their pairwise
completeness matrix $C$ is constant even between selected points,
since these sets only grow and the endpoint matrices agree.
All vertices at a selected point have joined these persistent classes
by the next selected point.

In each of many disjoint groups of four successive selected points
choose a whole designated arm entering between the first and second.
By the third point record for each type $\lambda$ the nonempty set
$I_\lambda\subseteq[p]$ of classes occupied by its vertices there.
Two groups have the same record by pigeonhole. Use the earlier arm
$B$ and the later arm $A$. Take $e$ to be the third point of the
earlier group, $d$ the third point of the later group and $d^+$ its
fourth point. Leave extra
selected points between the groups and after them, so that another
whole arm $R$ enters strictly above $d^+$ (Figure~\ref{fig:marks}).
For example one can space
groups by two unused points and use $2^{kf}+1$ groups, with two more
points at the end.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[thick,blueink,->] (0,0)--(12.6,0);
\foreach \x in {0.6,2.1,3.3,4.4,5.7,7.3,8.5,9.4,10.2,11.8}
  \fill[blueink] (\x,0) circle (1.7pt);
\foreach \x/\y/\a in {0.6/2.1/B,5.7/7.3/A,10.2/11.8/R}{
  \draw[accent,thick] (\x,.18)--(\x,.43)--(\y,.43)--(\y,.18);
  \node[text=accent,above] at ({(\x+\y)/2},.44) {$\a$};}
\node[below] at (3.3,0) {$e$};
\node[below] at (8.5,0) {$d$};
\node[below] at (9.4,0) {$d^+$};
\draw[blueink,thick] (3.3,-.56)--(3.3,-.73)--(9.4,-.73)--(9.4,-.56);
\node[below,blueink] at (6.35,-.75) {persistent classes and constant $C$};
\node[below] at (11.8,-.04) {toward root};
\end{tikzpicture}
\caption{A path towards the root. The arms $B$ and $A$ have the same
record. The later arm $R$ will determine adjacencies to the prefix.}\label{fig:marks}
\end{figure}

\subsection{Relations along the chosen interval}\label{sec:relations}
For each $z$ present at $d$, let its \emph{outcome} $b(z)$ be the index of its
persistent class at $d^+$. This is defined even for vertices on
temporary labels at $d$, since the map to $d^+$ has image precisely
the persistent labels. For vertices of $A$ and $B$ this index
already agrees with their persistent class at $d$.
Define $S_\lambda(j)$ as the adjacency of a type-$\lambda$ vertex
of $A$ to $U_j(e)$. This is well-defined by the label property and
the uniformity of arm types toward other vertices.
For $z$ present at $d$ outside $A$, the adjacency from a type
$\lambda$ in $A$ to $z$ is
\begin{equation}\label{eq:S}
 S_\lambda(b(z)).
\end{equation}
Indeed, use a type-$\lambda$ vertex of $R$ instead. It sees $z$ in
the same way, and at $d^+$ sees $z$ as it sees $U_{b(z)}(e)$.
The same formula holds for $A^*$ toward \emph{all} vertices present
at $d$, including $A$. Moreover, for $i\in I_\lambda$,
\begin{equation}\label{eq:H}
 H_{\lambda\mu}=S_\mu(i)
\end{equation}
by applying \eqref{eq:S} to a type-$\lambda$ vertex of $B$ in $U_i(e)$.
At every cut from $e$ through $d$, assigning a new type-$\lambda$
vertex to $U_i$ with $i\in I_\lambda$ gives the correct row toward
all still future vertices. Indeed that same vertex of $B$ agrees
with the new vertex both on the outside set $Z$ and on every arm
other than $B$, including vertices of $A$ still to come.

The data $(i,S_\lambda)$ with $i\in I_\lambda$ determine $\lambda$.
Indeed the witnesses distinguishing types lie outside the arms.
Those present at $d$ see the type by \eqref{eq:S}, and later ones
see its class $i$ at $d$. If $p=1$, symmetry in \eqref{eq:H} makes
$S_\lambda(1)=S_\mu(1)$ for every two types, hence $f=1$.

\subsection{Active vertices and the choice of markers}\label{sec:active}
Call all vertices of the expression other than $A$ the background.
This includes $B$ and all the other old arms. At a point $s$
between $e$ and $d$ a vertex $x$ of $A$ already present is
\emph{active} if it has a defect to some vertex $y$ of $A$ not yet
present. Its label contains only active vertices of $A$. Indeed
every vertex on that label has the same outcome $b(x)$ and the same
adjacency to $y$. For a background vertex the bit would be
$S_{\lambda(y)}(b(x))=H_{\lambda(x)\lambda(y)}$ by
\eqref{eq:S}--\eqref{eq:H}, a contradiction. The same equalities
show that every other arm vertex on the label has the same defect.
Let $a(s)$ count these active labels. None is persistent, since
each persistent class contains older background vertices.

An inactive vertex of $A$ with outcome $i$ has exactly the future
row of $U_i(s)$. For future background vertices use its representative
in $B\cap U_i(e)$, and for future vertices of $A$ use inactivity
and \eqref{eq:H}. Once inactive it stays inactive.

At a cut $s$, remove all vertices of $A$ from the prefix by
restriction. This is possible atom by atom. We obtain a background
prefix with $q$ classes, including $p$ distinguished classes, whose
names we take to be $1,\ldots,p$. We may also merge some other
background classes into the distinguished classes of their own
outcomes when explicitly justified below. Give the resulting
classes distinct names in $[q]$, and denote their outcomes by
$\beta(j)$, so $\beta(j)=j$ for $j\le p$.
The test we use has this prefix as its marker graph in the sense
of Section~\ref{sec:tests}, with
\[
 P(\lambda,j)=S_\lambda(\beta(j)),\qquad D_\lambda=I_\lambda.
\]
Use the actual final colors for $g$. Only the $p$ distinguished
markers receive new arm vertices. If
$C$ records a complete pair then all the marker classes of those
two outcomes are complete to one another by nesting at $d^+$.

Our procedure is to prove that $A$ passes this test. Then $A^*$
passes it too, so we can insert it into the background prefix.
We next replay just the part of $A$ up to $s$ on top of that
enlarged prefix (Figure~\ref{fig:replay}). This restores the original prefix, with inactive
vertices of $A$ assigned to their persistent destinations and $A^*$
added. The new vertices see the replayed ones correctly by
\eqref{eq:H}. We must justify both the label budget for the replay
and the continuation above $s$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\tikzset{piece/.style={minimum width=9mm,minimum height=6mm,
  rounded corners=2pt,draw=blueink,fill=blueink!7},
  arm/.style={piece,draw=accent,fill=accent!10}}
\foreach \y/\lab in {2/Original,1/Restricted,0/Insert and replay}
  \node[anchor=east] at (0,\y){\lab};
\foreach \y in {0,2}{
  \draw[blueink,->,thick](.15,\y)--(10.6,\y);
  \node[fill=white]at (9.5,\y){suffix};}
\draw[blueink,->,thick](.15,1)--(4.2,1);
\foreach \x/\i in {.85/1,3.55/2,6.25/3}
  \node[piece] at (\x,2) {$G_{\i}$};
\foreach \y in {0,1}
  \foreach \x/\i in {.85/1,2.2/2,3.55/3}
    \node[piece] at (\x,\y) {$G_{\i}$};
\node[arm] at (2.2,2){$A'$};
\node[arm] at (4.9,2){$A''$};
\node[piece,draw=rust,fill=rust!8] at (4.9,0){$A^*$};
\node[arm] at (6.25,0){$A'$};
\node[arm] at (7.6,0){$A''$};
\draw[dashed,rust](8.45,-.4)--(8.45,2.38)node[above]{cut $s$};
\end{tikzpicture}
\caption{Here two parts $A',A''$ of $A$ arrive among background pieces
$G_1,G_2,G_3$. Restriction keeps the background. After inserting
$A^*$ we replay the two parts in order, restoring the active classes
at the cut. The suffix may still contain vertices of $A$.}\label{fig:replay}
\end{figure}
\subsection{The cost of a union}\label{sec:replay}
The argument up to the count in Section~\ref{sec:obstacle}
works for arbitrary $k\ge2$.
If $p=1$, then $f=1$ as shown above, and all vertices of $A$ finish
in one color $c$. The first test gives the same construction for
$A^*$. Combine the two monochromatic graphs with distinct labels,
join if the unique entry of $H$ is one, and merge. Fix $x\in A$.
Restrict the original expression by deleting $A\setminus\{x\}$,
then replace the leaf of $x$ by the combined expression with its
output renamed to the leaf label of $x$. Every outside vertex sees
all of $A\cup A^*$ as it sees $x$, so this preserves the graph,
the final lists and $Q$. Hence assume $p\ge2$.

For a union $u$ on the path from $e$ to $d$, call the vertices of
the side subtree \emph{arrivals}. Let $D_u$ be the set of distinct
nonpersistent labels which, at this union before any mergers, either
\begin{enumerate}
\item contain an old active vertex, active just before $u$, or
\item receive an arrival in $A$.
\end{enumerate}
Write $D=\max_u |D_u|$. After a union every active class contains a
previously active vertex or an arm arrival. In particular
$a(s)\le D$ throughout. Activity cannot be created by a unary
operation.

\begin{lemma}[Replay]\label{replay}
For the marker choice in Section~\ref{sec:active}, if $q+D\le k$
then the full replay produces a positive test on $A$. It can also
be stopped at any point, keeping the active classes there and assigning
all other arm vertices to their distinguished markers.
\end{lemma}
\begin{proof}
Start with the marker atom and keep its $q$ labels throughout.
Before each union the only arm vertices off the markers are the
active ones, partitioned by their original labels. At a union $u$ reserve one
separate label for each member of $D_u$, retaining old active labels.
Take the original side subtree restricted to $A$. Its incoming
persistent labels go to the corresponding distinguished markers
and its other incoming labels to their reserved labels. These
are just renamings of the side subtree's output labels.

Perform all joins needed for new cross edges, then move the now
inactive arm vertices to their distinguished markers. The latter
operation is a merger of entire classes, since each reserved class is
part of a single original class. Unary steps on the path just update
the active labels. It remains to justify the joins. We give the
details because equality of future rows alone does not suffice.

\begin{enumerate}
\item Between reserved labels everything is a restriction of the
original union. The same holds for edges within a reserved label,
so none is required across the union inside such a label.
\item An arriving vertex $v$ on a distinguished label $i$ sees
all original old $U_i$ with bit zero. It also sees every old
inactive vertex placed there with bit zero by \eqref{eq:H}.
If $v$ needs an edge to an old marker of outcome $j$, the original
union requires the join of $U_i$ and $U_j$. Thus $i\ne j$ and
$C_{ij}=1$. All classes concerned, including vertices reassigned by
outcome, are complete to each other by nesting at $d^+$. This
handles all pairs of markers.
\item Let a reserved label $L$ have an arrival $v$ requiring an
edge to a marker of outcome $i$. The original union joins $L$
to $U_i$, so every arm vertex on $L$ sees the original $U_i(e)$
completely. This gives all edges to the marker itself, and the
original join covers arrivals on the distinguished label $i$.
If the arrival instead needs an edge to an old inactive
vertex now on distinguished label $i$, it needs the edge to the
marker too, by inactivity and \eqref{eq:H}.
For every old inactive $x$ moved to label $i$, the edge $vx$ is
required by inactivity. The original union must consequently
join $L$ to the actual old label of $x$. This gives completeness
from the whole reserved class to $x$ as well.
\item There is one more direction to check. An arrival $v$ on
a distinguished label $i$ may need an edge to an old active
vertex $x$ on $L$. Put $h=b(x)$. The original join implies that
$x$ sees $U_i(e)$ completely. Thus $H_{\lambda(v)\lambda(x)}=1$,
by \eqref{eq:H} and $i\in I_{\lambda(v)}$. Consequently $v$ sees
$U_h(e)$ completely. The original union requires the join of
the persistent labels $i,h$, so $i\ne h$ and $C_{ih}=1$.
This gives all required completeness between $L$ and the enlarged
label $i$ by nesting, since $L$ has outcome $h$.
\end{enumerate}

Finally the original complete pairs of markers remain complete.
For two distinguished markers this follows from $C$. For a
distinguished and an extra marker, every new arm vertex on the
former has a representative of its type in $B$ on that distinguished
marker in the actual background prefix. The extra marker contains
no vertices of $B$ and sees the new vertex like that representative.
The final destinations give the correct lists. This proves the lemma.
\end{proof}

\subsection{Continuing after a replay}\label{sec:continuation}
We will use the points just before and just after a union $u$.
The following moves describe the desired new labeling at a cut.
They need not be possible by relabeling the old expression in place.
We obtain the new labeling by restriction and replay.
At either point $s$ move each inactive vertex of $A$ to its
persistent destination, leaving the active classes alone.
At the point just after $u$ we may additionally wish to move the
background part of each class in $D_u$ to the persistent class of
its outcome. If such a class has a background part, it also contains
an inactive arm vertex. By the label property and inactivity, every
moved vertex has the same future row as its destination. Its eventual
color is unchanged. For brevity call an index \emph{represented}
if it belongs to
\[
 J=\bigcup_{\lambda\in F} I_\lambda .
\]
Every moved vertex has a represented outcome, as its class contains
an arm vertex.

\begin{lemma}[Possible interference]\label{interfere}
Moving just the inactive vertices preserves the suffix. In the case
of the additional background moves after $u$, if the suffix would
create an unwanted edge, all of the following hold.
\begin{enumerate}
\item Some class $T\in D_u$ of outcome $i$ has a background vertex
$z$ missing an edge to an unmoved background vertex $w$ on a
nonpersistent label $L$ of outcome $h\notin J$.
\item The class $T$ received an arm arrival at $u$.
The label $L$ was empty along the path just before $u$ and
receives only background vertices at $u$.
\end{enumerate}
\end{lemma}
\begin{proof}
Complete the prefix to its target induced graph before the moves.
The \emph{trajectory} of a vertex is its sequence of labels through
the subsequent unions, renamings and mergers. Follow the same
suffix, keeping the trajectories of unmoved vertices unchanged.
A vertex entering later sees each moved vertex correctly by its
future row. Any pair both moved, or one moved and one already on
a persistent label, is safe. Indeed their new trajectories either
coincide or a join between them requires a complete pair of $C$,
and by $d^+$ they already belonged to the corresponding persistent
classes in the original construction. After $d^+$ all trajectories
agree with the original ones.

Thus a problem would require a moved $z$ of outcome $i$ and an
unmoved $w$ on an old nonpersistent label $L$, with $zw$ absent.
A later join, before the trajectories have coalesced with their
originals, joins the trajectory of $U_i$ to that of $w$.
In particular $w$ is complete to $U_i(s)$. By normal form this
join is forced by a cross edge at a later union. There cannot be
an arrival on the trajectory of $w$ at that union. Such an arrival
would see the old $U_i$, hence also $z$ by the future row property.
The original expression would have to join its label, containing
$w$, to the original label of $z$, impossible since $zw$ is absent.
Consequently there is an arrival $y$ on the trajectory of $U_i$,
adjacent to $w$.

Suppose $h=b(w)$ is represented. If $w\in A$, put $\mu=\lambda(w)$ and take a vertex of its type in $B\cap U_h(e)$. If $w\notin A$, take a type
$\mu$ with $h\in I_\mu$ and a vertex of that type in $B\cap U_h(e)$.
In either case $y$ must be adjacent to that representative.
Here are the details. Choose $\lambda$ with $i\in I_\lambda$.
All of $B$ is on persistent labels, so $w\notin B$.
Since $w$ is adjacent to a type-$\lambda$ vertex of $B\cap U_i(e)$,
we have $S_\lambda(h)=1$ by \eqref{eq:S}
and arm uniformity (use $H$ if $w\in A$).
Thus $S_\mu(i)=H_{\lambda\mu}=1$, with $\mu=\lambda(w)$
in the first case. The vertex $y$ joins the persistent class $i$
before $d^+$, so the later arm $R$ sees it with this bit. By
uniformity the representative in $B$ does too. Therefore $y$
forces a join of two persistent classes, impossible if $i=h$
and otherwise implying $C_{ih}=1$. But the latter would force
$zw$ by $d^+$. This proves $h\notin J$ and hence $w\notin A$.
Also $z$ cannot be in $A$, since then its representative in
$B\cap U_i(e)$ would see $w$ exactly as $z$ does.
This proves the assertion for moves of inactive vertices alone.

For the additional moves take $s$ just after $u$. Let $T$ be the
label of $z$ there. It cannot contain a vertex $x$ active just
before $u$. Otherwise take a defect $xv$ with $v$ still outside
the earlier prefix. If $v$ is still to come after $u$, then $x$
and $z$ cannot share a label. If $v$ arrives at $u$ and the
matrix bit is zero, the required edge $xv$ forces the absent
edge $zv$ at this union. If the matrix bit is one, $y$ from
the preceding argument must see a representative of $v$ in
$B\cap U_{b(v)}(e)$, since $S_{\lambda(v)}(i)=1$. This forces
$C_{i,b(v)}=1$ (or an impossible within-label edge) and contradicts
the missing edge $xv$. Thus $T$ received an arm arrival $a$
at $u$ by the definition of $D_u$.

Finally $L$ receives no arm vertex because $h\notin J$.
If $L$ had an old vertex before $u$, then $a$ would have to
see it with bit $S_{\lambda(a)}(h)=1$, since $w$ sees all of
$U_i(s)$ including the representative of $a$. The join between
$T$ and $L$ at $u$ would force $zw$. Thus $L$ is new as claimed.
\end{proof}

\paragraph{How to use a safe cut.}
Use the background classes at the cut after the justified moves
as the markers of Section~\ref{sec:active}. When $q+D\le k$, the
full replay in Lemma~\ref{replay} proves that $A$ passes the test.
By equality of profiles we have a witness for $A^*$. Substitute
the restricted background prefix for the marker atom in that witness.
Now use this enlarged prefix in place of the markers in the partial
replay of $A$ up to the cut. This recovers all original active
classes. Every complete pair required of the markers in this replay
is still complete by the test. Cross adjacencies to $A^*$ are
correct by \eqref{eq:H}.

The suffix remains safe with $A^*$ present. Every added vertex
has the future row of its representative in $B$. For old pairs
of distinct persistent classes the required completeness follows
from the test and $C$, including edges to replayed arm vertices
by their representatives in $B$. For a persistent class and any
other old class, use the representative of the added vertex in
$B$, which sees each vertex in that other class in the same way.
All final lists hold, and this reasoning also preserves $Q$.

\section{Finding room for the new arm}\label{sec:obstacle}
Pick a union $u$ maximizing $|D_u|$. If there are no unions with arm
arrivals there is no arm, so this choice exists. Count occupied
labels immediately before and at the union, with the path input
as the earlier side. Put
\begin{align*}
 r & = \#\{\text{labels in }D_u\text{ already containing background before }u\},\\
 l & = \#\{\text{labels empty before }u\text{ and occupied at }u
                  \text{ outside }D_u\}.
\end{align*}
The $r$ labels all receive arm arrivals, since an old active class
is pure. Let $q_-$ count background classes just before $u$. As
every old nonempty class consisting solely of arm vertices might
or might not be active, we use the following upper bound by counting
the union of the two sets of labels. Their intersection has size $r$ and the $l$ new labels are in neither set. Hence
\[
 q_-+D\ \le\ k+r-l.
\]
If $r\le l$, use the earlier cut with only the inactive arm moves.
Otherwise try the later cut with all the additional moves of
Lemma~\ref{interfere}. If successful, at most $k-D$ background
classes remain since every label of $D_u$ is free of background.
This also suffices.

If both arguments fail, the lemma gives a new background-only
label outside $D_u$. Therefore
\begin{equation}\label{eq:gap}
  l\ge1,\qquad D\ge r\ge l+1\ge2,\qquad
  p+D+l\le k,\qquad J\subsetneq[p].
\end{equation}
Since $p\ge2$ this cannot occur for $k\le4$.

\subsection{The remaining cases through six labels}\label{sec:six}

Here we use the restriction to singleton atoms in the arms.
Write $T$ for the set of old nonpersistent labels counted by $r$.
If both insertion attempts fail, \eqref{eq:gap} and $k\le6$ force
\[
 2\le p\le3,\qquad l=1,\qquad 1\le |J|\le p-1 .
\]
Indeed $p\ge4$ costs at least $4+2+1$ labels and $l\ge2$ costs
at least $2+3+2$. Lemma~\ref{interfere} supplies a background
vertex $w$ arriving at $u$ on a new label, with outcome
$h=b(w)\notin J$.

\begin{claim}[A fixed coordinate]\label{cl:fixed}
For each $i\in J$, all types $\lambda$ with $i\in I_\lambda$
have the same bit $S_\lambda(h)$.
\end{claim}
\begin{proof}
For each such $\lambda$, choose a type-$\lambda$ representative
$x_\lambda\in B\cap U_i(e)$. The vertex $w$ is outside both $A$
and $B$. By arm uniformity and \eqref{eq:S},
$\adj(w,x_\lambda)=S_\lambda(b(w))=S_\lambda(h)$.
All the $x_\lambda$ had the same label at $e$, and $w$ arrived
later. Thus the left side is independent of $\lambda$.
\end{proof}

Define the \emph{groups} of $A$ by putting two vertices together
exactly when they have equal values of the pair
\[
                \bigl(b(x),S_{\lambda(x)}\bigr),\qquad x\in A.
\]
Every such pair occurs also as $(i,S_\lambda)$ with $i\in I_\lambda$,
and conversely. For a fixed $i$, the coordinates in $J$ are fixed
as well. Indeed for any $j\in J$ fix $\mu$ with $j\in I_\mu$.
For every $\lambda$ with $i\in I_\lambda$,
\begin{equation}\label{eq:quotient}
 S_\lambda(j)=H_{\lambda\mu}=S_\mu(i).
\end{equation}
Only coordinates outside $J\cup\{h\}$ may vary. By
Claim~\ref{cl:fixed}, the number of groups is at most
\[
 |J|\,2^{p-|J|-1}=
 \begin{cases}
 1 & p=2,\ |J|=1,\\
 2 & p=3,\ |J|=1,\\
 2 & p=3,\ |J|=2 .
 \end{cases}
\]
Recall that $(i,S_\lambda)$ determines $\lambda$.
With one group, all vertices of $A$ have one type and one final
label. The monochromatic substitution in Section~\ref{sec:replay}
applies exactly as for $p=1$. In particular this settles $p=2$
even if the arm entered in several batches.

\begin{claim}[The two-group case]\label{cl:whole}
If there are two groups, $k=6$, $p=3$, $D=r=2$ and the whole arm
$A$ arrives at $u$. Every label receiving an arm vertex contains
old background. Moreover $H=0$ and $G[A]$ is connected.
\end{claim}
\begin{proof}
The parameter values follow from $p+D+l\le k$ and $D\ge r\ge2$.
An active label before $u$ would belong to $D_u$ and contain no
background, contrary to $D=r$. At $u$ each arm arrival uses either
a persistent label or one of the two labels in $T$, both of which
already contain background. Thus no arm vertex is active just
after $u$ either. Since there is at least one arm arrival,
connectivity of the defect graph implies that all of $A$ arrives
at $u$.

Write $H'_{ij}$ for the common bit in \eqref{eq:quotient} for
$i,j\in J$. Each diagonal bit is zero. Indeed, take an arm arrival
of outcome $i$. It cannot have an edge to an old vertex on its own
label, and that vertex has outcome $i$. If $J$ consists of two
indices $i,j$ and $H'_{ij}=1$, then each arrival of outcome $i$
needs an edge to the old background vertex on every arrival label
of outcome $j$. This forces complete joins between all such pairs
of labels. Hence all pairs in $A$ of the two outcomes have their
prescribed bit one. No defect connects the two nonempty outcome
groups, contradicting connectivity. This proves $H=0$. Since all
atoms of $A$ are singletons, the defect graph is now precisely $G[A]$.
\end{proof}

\subsection{Replacing an arm inside the side subtree}\label{sec:inside}

Write $A_1,A_2$ for the two groups. No label at $u$ contains vertices from both groups, since a label fixes its outcome and its adjacency
to every $U_j(e)$ for its arriving arm vertices. Indeed, those
vertices had that label in the side subtree while every $U_j(e)$
was outside. We do not assume that the two labels in $T$ correspond
one-to-one to the groups, or rule out arrivals on persistent labels. We will need only that each group
can be recovered by merging output classes after restricting the side subtree to $A$.

There are five occupied labels just before $u$. We find two spare
labels \emph{inside} the side subtree (Figure~\ref{fig:space}).
This is the only case where we use the isolated-arm test.

\begin{lemma}[Two free labels after restriction]\label{lem:space}
Let $v$ be the lowest node of the side subtree containing all
vertices of $A$, taken immediately after the union and its required
joins, before any mergers. After restricting its prefix to
$X_v\setminus A$, at most four labels are occupied.
\end{lemma}
\begin{proof}
Both groups are nonempty. The arms consist of singleton atoms,
so $v$ is a binary union with arm vertices in both children.
Since $G[A]$ is connected, there is an edge $xy$ of $A$ across
this union. It forces a join of two distinct labels.

Suppose a background vertex $z$ were on the label of $x$ at $v$.
It follows $x$ up to $u$ and thus has outcome $b(x)\in J$.
By \eqref{eq:S} and $H=0$, $z$ misses $y$, contradicting the
forced complete join. The same holds for the label of $y$.
Both labels therefore disappear under restriction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\draw[thick,blueink] (1,0)--(2.6,1.3)--(4.2,0);
\draw[thick,blueink] (2.6,1.3)--(3.8,2.6)--(6,1.3);
\node[draw=blueink,circle,fill=white] at (2.6,1.3) {$v$};
\node[draw=blueink,circle,fill=white] at (3.8,2.6) {$u$};
\node[draw=accent,fill=white,circle] at (1,0) {$x$};
\node[draw=accent,fill=white,circle] at (4.2,0) {$y$};
\draw[accent,very thick] (1.25,0)--(3.95,0);
\node[below,accent] at (2.6,-.05) {crossing edge in $A$};
\node[below] at (6,1.3) {old prefix};
\foreach \x in {0,...,5}{
 \draw[blueink,rounded corners] (7.5+.85*\x,1.45) rectangle +(0.7,.58);
 \draw[blueink,rounded corners] (7.5+.85*\x,.26) rectangle +(0.7,.58);}
\foreach \x in {0,...,3}{
 \fill[blueink!18] (7.53+.85*\x,1.48) rectangle +(.64,.52);
 \fill[blueink!18] (7.53+.85*\x,.29) rectangle +(.64,.52);}
\node[accent] at (11.25,1.74) {$x$};
\node[accent] at (12.10,1.74) {$y$};
\node at (10,2.37) {labels at $v$};
\node at (10,-.1) {after deleting $A$};
\end{tikzpicture}

\caption{The two endpoint labels contain only arm vertices.
At most four labels remain occupied after restriction, indicated
by the shaded boxes.}\label{fig:space}
\end{figure}

\paragraph{Constructing the replacement.}
For $a\in\{1,2\}$ let $i_a$ be the outcome of group $A_a$ and let $g_a$
be its eventual final label. Use local labels $1,2$ for the two
groups. The isolated-arm test requires that type $\lambda$ finish
on a label $a$ for which $A_a$ contains that type and $g_a$ is
on the vertex's original list. Restricting the side subtree to $A$
proves positivity. Thus $A^*$ passes the same test. Keep the actual
restriction for $A$, so both local groups occur even if the test
for $A^*$ uses only one. Take the disjoint union of the two outputs
on the same local labels. This is correct because $H=0$.

At $v$, restrict the old expression to its background and add this
graph with two output labels on the two freed labels. If the background is empty
use the graph alone. For each group $a$ join it to every required
background label. Each such label consists of vertices with a common
outcome $j$ and the desired bit is $S_\lambda(j)$ for any type of
$A_a$. These joins are therefore legal. At this stage the entire
induced graph is correct.

\paragraph{Restoring the old continuation.}
Choose a representative $x_a\in A_a$ for each group. Send the
entire group, including its new vertices, to the old label of
$x_a$ at $v$. These two targets are distinct because labels occupied by the two groups
are disjoint at $u$. This is a map on the occupied labels. Merge the fibers
of the map first and then permute the surviving labels. This also
works if a freed label is itself a target for the other group. Leave all background trajectories unchanged.
Now follow the old suffix.

Here are the details that ensure this change is safe.
\begin{enumerate}
\item Every vertex of the enlarged group has the same adjacency as
$x_a$ to every background vertex. Up to $d$ this follows from
\eqref{eq:S} and its common row. Beyond $d$ use the representative
of its type in $B\cap U_{i_a}(e)$ and the fact that $x_a$ is
in $U_{i_a}$ at $d$. In particular the new vertices have the right
future rows. The prescribed final lists hold by the test.
\item A later join of distinct labels cannot join the two
representative trajectories. Between $v$ and $u$, including the
union at $u$ viewed from the side subtree, a required join of these
trajectories would have to involve a newly entering vertex on one
of them. That vertex has outcome in $J$ and lies outside $A$, so
it misses the other representative by \eqref{eq:S}. This contradicts
the required complete join. After $u$ each trajectory contains an
old background vertex of its own outcome by Claim~\ref{cl:whole}, which misses
the opposite representative. The same obstruction applies to the
final complete-pair requirement $Q$ if their final labels differ.
\item Thus no join can create an unwanted edge inside the enlarged
arm graph. Joins to background vertices, including those already
present at $v$, are safe by the first point and the presence of the
representatives. All required future edges are created when the
corresponding representative edges are created. The same reasoning
verifies $Q$ for pairs involving background vertices.
\end{enumerate}
This completes the proof of Lemma~\ref{insert} through six labels.
\hfill$\square$

\subsection{Example of the change of subtree}
Consider three persistent labels $U_1,U_2,U_3$, two temporary labels
$T_1,T_2$ and a free label $W$. Start with an edge $b_1b_2$ on
$U_1,U_2$ and a common neighbor on $U_3$. Add an isolated vertex
on each of $U_1,U_2$, then add $z_i$ on $T_i$ and join $T_i$ to
$U_3$ for $i=1,2$.

Let the side subtree at $u$ produce a triangle $a_1,a_2,w$
on $T_1,T_2,W$, with $A=\{a_1,a_2\}$. After the union, join
each $T_i$ to $U_3$ and each $U_i$ to $W$ for $i=1,2$.
Next add vertices $y_i$ on $U_i$ and repeat the joins to $W$.
Finally merge $T_i$ into $U_i$ and $W$ into $U_3$.
The earlier prefix has only one spare label. At the later cut,
merging the $z_i$ into $U_i$ prematurely would create the unwanted
edges $z_iw$ when the $y_i$ arrive.

To insert another edge $c_1c_2$ with the same external behavior
as $a_1a_2$, first build the two edges separately. Use $T_1,T_2$
on both edges, take their disjoint union and only then add $w$
on $W$ and join it to $T_1,T_2$. This gives the modified side
subtree. The outer joins now reach both copies and still miss
$z_1w,z_2w$. Joining $T_1$ to $T_2$ after combining the two edges
would incorrectly connect the copies. This illustrates the reason
for checking the two trajectories in the preceding proof.

%% file: recursion.tex
\section{An explicit recognition algorithm}\label{sec:time}

We give numerical choices for the constants first. The large size of
these bounds is one reason to distinguish a direct algorithm from an
efficient implementation.

\subsection{How many arms suffice?}\label{sec:constants}
Put $f_0=k2^k$. An upper bound on the number of bits in a profile is
\[
 P_0=k+k^k2^{k f_0}
       +\sum_{q=1}^k 2^{\binom q2+2qf_0}k^q .
\]
Indeed, for each marker count $q$ we choose a graph on the markers,
two subsets of $F\times[q]$ (the adjacency and the allowed destinations),
and a map from $[q]$ to $[k]$. The first two terms account for the
two tests without markers.

We next compute a sufficient value of $N$ in Lemma~\ref{insert}.
The number of colors of pairs of marked points in Section~\ref{sec:insert}
is at most
\[
 c=(k+1)^k\,2^{2k+2\binom{k}{2}} .
\]
For each label we record an image or absence, and for each endpoint
we record occupied labels and the complete pairs. Set
\[
 h=6(2^{k f_0}+1)+2,\qquad t=c(h-1)+1,\qquad
 s_0=1,\quad s_{i+1}=1+c s_i .
\]
From $s_t$ marks choose the first mark and retain the largest class
of later marks having one common color to it. Repeat this operation
$t$ times. At each step with $s_{i+1}$ or more marks available at
least $s_i$ remain. Among the $t$ chosen marks, $h$ have the same
recorded color to all their successors in the chosen sequence.
Their pairs are therefore monochromatic. The choice of $h$ provides
the required groups of four with two intervening marks and a final
gap for $R$.

Finally put
\[
 w_0=1,\qquad w_{i+1}=2w_i+3kf_0,\qquad N=w_{s_t}+kf_0+1 .
\]
The bound on consecutive marked weights in Section~\ref{sec:insert}
shows that fewer than $s_t$ marks would give final weight less than
$N$. This supplies all the constants used in the insertion proof.

\subsection{Recursion and reconstruction}
\begin{proof}[Proof of Theorem~\ref{main}]
For $2\le k\le6$ take
\[
                    M=2^{P_0}N+2(k+2)+1 .
\]
Use the following procedure on the instances of Section~\ref{sec:dp}.
The initial instance has one vertex per atom, every list equal to
$[k]$, and $Q=\varnothing$.

\begin{enumerate}
\item Accept an empty instance. Otherwise run Lemma~\ref{count}
with threshold $M+1$. If it returns the family $\mathcal X$, use
the dynamic program of Lemma~\ref{dp} and return its answer.
\item From the family of arms returned in the other case, retain
$M$ ordinary arms. Let $[s,2s)$ be their size interval. Compute
each profile by calling the procedure recursively on the tests of
Section~\ref{sec:tests}. Retain a witness for each positive answer.
\item Choose $N+1$ arms of one profile. Delete one of them, leaving
all lists on the remaining vertices, the remaining atoms and $Q$
unchanged. Solve recursively. Return a negative answer if this
call fails. On success reinsert the deleted arm by Lemma~\ref{insert}.
\end{enumerate}

At most one arm meets the exceptional atom, and there are at most
$2^{P_0}$ profiles, so both choices are possible. We have $Ms\le n$.
The test instances have at most $2s+k$ vertices, and the deletion
removes at least $s$ vertices. All calls are on smaller instances.
A positive instance stays positive under deletion. For the converse,
the retained $N$ arms and the deleted arm satisfy Lemma~\ref{insert}
with all other vertices treated as outside. In particular every
remaining arm outside the chosen family sees each type uniformly
by $H$, and the distinguishing witnesses are still present. This
proves correctness by induction on $n$.

Here are implementation details for the reconstruction in step~3.
Starting with the returned expression, compute the path, marks and
homogeneous sequence by the choices just described. Select two
groups of marks with equal records and a later arm $R$. For $p=1$
use the monochromatic substitution of Section~\ref{sec:replay}.
Otherwise choose a maximizing union $u$ by scanning
the path. If $r\le l$, use the earlier cut. If $r>l$, check the
later cut by following the modified labels of the prefix vertices
through the suffix and checking each join against the target graph.
If safe, use this cut. In either successful case the required
marker test is identified by the prefix classes and the recorded
outcomes. Its stored witness for $A^*$ and the partial replay of
$A$ give the insertion. If the check fails, compute the groups of
vertices of Section~\ref{sec:six}. With one group use monochromatic
substitution. With two groups use the construction of
Section~\ref{sec:inside} and its isolated-arm test.
All choices among tied possibilities can use the input order.
Each expression can be kept in the normal form of
Observation~\ref{obs:labels}, consolidating consecutive changes of
labels into a single map. It then uses $O_k(n)$ operations, since
each atom occurs once. Thus reconstruction takes polynomial work
outside the recursive calls.

For clarity, we bound the exponent as well. There are
$O_k(n^{k+\binom k2})$ guesses in Section~\ref{sec:cuts}.
In the enumeration case, for each signature set there are at most
$1+n2^{M(1+\lfloor\log_2 n\rfloor)}$ choices of a partial ideal.
Thus the number of candidates, including repetitions, is
$O_k(n^a)$ for
\[
                  a=k+\binom k2+(M+1)2^{f_0}.
\]
Testing implications and computing reachability take at most cubic
time per guess or candidate. Even scanning the entire list for the
union of each pair of sets and inspecting all vertex pairs at each
transition gives an upper bound $O_k(n^{3a+6})$ on the local work.
This bound also covers the reconstruction scans and the construction
of the test inputs.

Take the first integer $b\ge3a+8$ satisfying
\[
             MP_0(k+2)^b/M^{b-1}\le\tfrac12 .
\]
It exists since $M>2(k+2)$. There is one recursive call of size
at most $n-s$ and at most $MP_0$ of size at most $(k+2)s$. Since
$Ms\le n$,
\[
 MP_0((k+2)s)^b\le \tfrac12 s n^{b-1},
 \qquad n^b-(n-s)^b\ge s n^{b-1}.
\]
Induction with a sufficiently large leading constant gives time
$O_k(n^b)$, including construction of the expression.
\end{proof}

\paragraph{The next bound.}
For seven labels, \eqref{eq:gap} allows $p=4$, $D=r=2$,
$l=1$ and three represented outcomes. The count from
Section~\ref{sec:six} then allows three groups. Even when $H=0$,
a single crossing edge in Lemma~\ref{lem:space} guarantees only
two free labels. We next construct graphs where accommodating
three output classes imposes a packing constraint.

%% file: tree.tex
\section{Seven labels and six prescribed outputs}\label{sec:tree}

We turn to Theorem~\ref{th:main}. First we ask for an expression
with specified output classes. Six such classes leave a seven-label
expression only one spare label. We use this restriction to force
a choice between the two children of a binary tree.

\subsection{The last union}
An output specification is a partition of the vertices into at most
$k$ nonempty classes. Vertices must have equal final labels exactly
when they belong to the same class. We may name the classes freely
by Section~\ref{sec:prelim}. Restriction intersects each class with
the retained set. We always discard empty classes.

For a partition $\PP$ of $V(G)$ let $\res(G,\PP)$ be the graph obtained
by deleting all edges between pairs of distinct parts complete to
one another. Edges inside a part stay in the graph. We use the
following consequence of the last-union criterion in
Szeider~\cite[proof of Proposition~A]{S}.

\begin{lemma}[Last union]\label{lem:last}
If $G$ has at least two vertices and has a $k$-expression with
prescribed outputs $\PP$, some refinement $\QQ$ of $\PP$ into at most
$k$ parts has disconnected $\res(G,\QQ)$. Moreover $G$ can be
constructed with the outputs $\QQ$.
\end{lemma}
\begin{proof}
Use the partition at the last union. No residual edge crosses it.
Make any subsequent joins on the classes of this partition before
carrying out subsequent mergers, and omit the mergers.
\end{proof}

In particular with six outputs and seven labels, only a single
binary split of an output class is available if the residual graph
is connected. After finding a forced split we can restrict to some
vertices and apply the same argument again.

\subsection{Jobs and backgrounds}

A \emph{job} is a connected graph with three nonempty color classes
$\R,\B,\C$. These colors prescribe outputs and need not form a proper
coloring. Our jobs will have the following two forms.
\begin{itemize}
\item A unit $\unit$ is the path $r\,b\,c$ with colors
$\R,\B,\C$ in this order.
\item An item $\itemgraph(s)$, for an integer $s\ge1$, consists of
$s$ disjoint units and one additional vertex of color $\R$ adjacent
to exactly their $s$ vertices of color $\C$.
\end{itemize}
The additional vertex connects the units (Figure~\ref{fig:leaf}).

For a nonempty rooted full binary tree $T$ we define a background
graph $H(T)$ with five outputs $\R,\B,\D,\E,\W$. We call $\W$ the
\emph{clock}. In the final reduction it will force the jobs of one
tree to enter an expression at a common union. Given a collection
$\mathcal J$ of jobs, form $H(T;\mathcal J)$ by adding the jobs
disjointly and joining every job vertex of color $\R$ or $\B$ to
every vertex of $\W$. There are no other new edges. The job colors
$\R,\B$ extend the corresponding background outputs, and $\C$ is
a sixth output consisting only of job vertices.
We call the collection \emph{feasible at $T$} if this specified graph
has a seven-label expression.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.08cm,y=.75cm,
 r/.style={draw=rust,fill=rust!8,circle,minimum size=5.8mm,inner sep=1pt},
 b/.style={draw=blueink,fill=blueink!8,circle,minimum size=5.8mm,inner sep=1pt},
 c/.style={draw=accent,fill=accent!8,circle,minimum size=5.8mm,inner sep=1pt}]
\foreach \i in {0,1,2}{
 \node[r] (r\i) at (0,-\i) {$\R$};
 \node[b] (b\i) at (1,-\i) {$\B$};
 \node[c] (c\i) at (2,-\i) {$\C$};
 \draw (r\i)--(b\i)--(c\i);}
\node[r] (t) at (3,-1) {$\R$};
\foreach \i in {0,1,2} \draw (c\i)--(t);
\node at (1.5,-3) {$\itemgraph(3)$};
\foreach \v/\name/\a/\kind in {a/r/150/r,A/\bar r/90/r,e/e/30/c,B/\bar b/-30/b,b/b/-90/b,d/d/-150/c}
 \node[\kind] (\v) at ([shift={(7,-1)}]\a:1.55cm) {$\name$};
\draw (a)--(A)--(e)--(B)--(b)--(d)--cycle;
\node at (7,-3.85) {Leaf outside $\W$};
\end{tikzpicture}
\caption{An item and the six-cycle of a leaf. The extra red vertex
on the left connects the three units. On the right, $w$ sees all
six vertices and $v$ misses precisely $r,b$.}\label{fig:leaf}
\end{figure}

\subsection{A leaf}\label{sec:leaf}
For a leaf the background outside $\W$ is the six-cycle
\[
             r,\ \bar r,\ e,\ \bar b,\ b,\ d,\ r .
\]
The outputs are $\R=\{r,\bar r\}$, $\B=\{b,\bar b\}$,
$\D=\{d\}$ and $\E=\{e\}$. The class $\W$ consists of two adjacent
vertices $w,v$. The vertex $w$ sees all six cycle vertices, and
$v$ sees all except $r,b$.

\begin{lemma}\label{lem:leaf}
At a leaf the empty collection and one unit are feasible. Two units
are infeasible.
\end{lemma}
\begin{proof}
Build the background without $w$ on seven distinct labels. Merge
$r,\bar r$, add $w$, join it to all the other classes and perform
the remaining mergers. To add one unit, add its first two vertices
on two fresh labels, join them together and to $\W$, and merge
the first into $\R$. Add its last vertex on a fresh label, join
it to the second and send the second into $\B$.

For two units restrict first by deleting $w$. The six remaining
outputs include $\W=\{v\}$. We show that the residual graph
stays connected with no split and with every single split.
The edges from $v$ to $d,e$ may be discarded. If $\C$ is split,
each edge to a unit's middle vertex still survives because $\B$
also contains background. The same holds with no split. In either
case the graph stays connected via the cycle and the edges from
$v$ to $\bar r,\bar b$ and to the first two vertices of each unit.

Now split $\R$ or $\B$. The edge between the two background vertices
of that color survives, since if separated the two classes cannot
be complete in the presence of the unit vertices. At most one of
their two edges to $d,e$ is lost, since losing such an edge requires
isolating its endpoint in the split color. The other half of the
cycle, through the unsplit color, stays connected to $v$.
Both edges of each unit survive. For the edge to its last vertex
use that the two last vertices share $\C$. The unit is still
attached to $v$ through the unsplit color. This proves the
claim, contradicting Lemma~\ref{lem:last}.
\end{proof}

\subsection{An internal node}\label{sec:branch}
Let $T_0,T_1$ be the two child trees. Start from disjoint copies
of $H(T_0)$ and $H(T_1)$, denoting their output sets by subscripts
$0,1$. Use $i\in\{0,1\}$ and put $\bar i=1-i$.
The \emph{body} of child $i$ consists of its vertices outside $\W_i$.
Make $\W_0$ complete to $\W_1$, and make $\W_i$ complete to
$\R_{\bar i}\cup\B_{\bar i}$. These are the only edges between the
children.

Add six vertices inducing the path $d_0 x_0 x_1 d_1$ and the
separate edge $ze$. These two components control the order in
which output classes can split. The edge will separate the two
clocks, and the path will distinguish the two ends of the branch
by their opposite clock neighborhoods. Their neighbors in the two children are
given by the table. The vertices $d_i$ are new, distinct from all
vertices in the old classes $\D_i$.
\[
\begin{array}{c|c|c}
\text{new vertex}&\text{neighbors in the children}&\text{output}\\ \hline
x_i & \W_{\bar i}&\R\\
d_i & \W_0\cup\W_1&\D\\
z   & \W_0&\B\\
e   & \W_0\cup\W_1&\E
\end{array}
\]
The full outputs of $H(T)$ are
\begin{align*}
 \R &= \R_0\cup\D_0\cup\R_1\cup\D_1\cup\{x_0,x_1\},&
 \D &= \{d_0,d_1\},\\
 \B &= \B_0\cup\E_0\cup\B_1\cup\E_1\cup\{z\},&
 \E &= \{e\},\\
 \W &= \W_0\cup\W_1 .
\end{align*}

\begin{observation}\label{obs:inv}
In every background the five classes are nonempty, $\W$ is a clique,
and $\D,\E$ are complete to $\W$. Both $\R$ and $\B$ contain a
vertex complete to $\W$ and a vertex with a nonempty proper
neighborhood in $\W$. Every connected component after deleting
$\W$ contains a vertex with a nonempty proper neighborhood in $\W$.
\end{observation}
\begin{proof}
These properties hold at a leaf. In each child the vertices of
$\R_i,\B_i$ gain all of $\W_{\bar i}$, so completeness and a
nonempty proper neighborhood are both preserved. The two new
components outside $\W$ contain $x_0$ and $z$, respectively.
The other assertions follow from the definition.
\end{proof}

\begin{lemma}[Combining collections]\label{lem:combine}
If $\mathcal J_i$ is feasible at $T_i$ for $i=0,1$, their disjoint
union is feasible at $T$.
\end{lemma}
\begin{proof}
Combine the two expressions, using the following seven labels.
Job vertices are included in their respective child classes.
\[
 P_i=\R_i\cup\D_{\bar i},\qquad Q_i=\B_i\cup\E_{\bar i}
 \quad (i=0,1),\qquad \W_0,\ \W_1,\ \C .
\]
Join the two $\W$ classes to each other. Join $\W_{\bar i}$
to $P_i,Q_i$. The parts in its own child are already complete
to it by Observation~\ref{obs:inv}. Merge $Q_0,Q_1$.

Add the path on the four new vertices as a separate operand with
$x_i$ on $P_i$ and $d_0,d_1$ on a fresh label $\D$.
Join $\W_{\bar i}$ to $P_i$ again and join both $\W$ classes to
$\D$. Merge $P_0,P_1$. Add $z$ on a fresh label, join it to
$\W_0$ and merge $\W_0,\W_1$. Add $e$ on a fresh label, join it
to $z$ and the merged $\W$, and send $z$ into the merged $Q$
class. Each merger freed the label needed in the next step.
\end{proof}

%% file: splits.tex
\subsection{Forcing the split}\label{sec:split}

\begin{lemma}[Separating collections]\label{lem:separate}
Suppose $\mathcal J$ contains at least two jobs and is feasible at
an internal node $T$. Then it has a partition into two collections
feasible at $T_0,T_1$, respectively. One collection may be empty.
\end{lemma}

The point of the hypothesis on the number of jobs is that no job
vertex is adjacent to all of $\C$. We apply Lemma~\ref{lem:last}
four times. The classes forced to split correspond to the four
mergers in Lemma~\ref{lem:combine}, in reverse order. After each of
the first three splits we discard the vertices that forced it.

\paragraph{The four partitions.}
Use $\R_i,\B_i,\D_i,\E_i$ for the child \emph{background} classes,
without job vertices. Let
\[
 R=\R_0\cup\D_0\cup\R_1\cup\D_1\cup\{\text{red job vertices}\},
 \qquad
 B=\B_0\cup\E_0\cup\B_1\cup\E_1\cup\{\text{blue job vertices}\},
\]
where red and blue mean colors $\R$ and $\B$, respectively.
Abbreviate $X=\{x_0,x_1\}$, $D=\{d_0,d_1\}$ and
$\W=\W_0\cup\W_1$. The rows below each have six classes.
The last column lists the vertices to discard before the next row.
\[
\begin{array}{cllllllcc}
\toprule
 \text{row}&\multicolumn{6}{c}{\text{classes}}&\text{split}&\text{discard}\\
\midrule
0 & R\cup X&B\cup\{z\}&D&\{e\}&\W&\C&B\cup\{z\}&\{e\}\\
1 & R\cup X&B&D&\{z\}&\W&\C&\W&\{z\}\\
2 & R\cup X&B&D&\W_0&\W_1&\C&R\cup X&X\cup D\\
3 & P_0&P_1&B&\W_0&\W_1&\C&B&\varnothing\\
\bottomrule
\end{array}
\]
In row 3, $P_0,P_1$ partition $R$ and each $P_i$ is complete to
$\W_{\bar i}$. We will obtain this condition from row 2. In particular
$P_i$ contains $\D_{\bar i}$ and every vertex of $\R_i$ missing
a neighbor in $\W_i$. The former vertices see only $\W_{\bar i}$
among the two clock classes, and the latter see all of
$\W_{\bar i}$ but only part of $\W_i$. Thus each $P_i$ contains
vertices from both bodies. The placement of the other vertices is
still open.

\begin{proof}[Proof of Lemma~\ref{lem:separate}]
Consider the current row with either no split or an arbitrary split
of one class into two. Form the residual graph for this partition.
In the following connectivity checks the term \emph{survives} means
that an edge is present in that residual graph.

\paragraph{Edges inside the bodies and jobs.}
Every edge within a body and every edge within a job survives.
For edges not involving $\C$, the relevant classes before a split
are the ones containing the two bodies, namely the classes carrying
$R,B$ or $P_0,P_1,B$. Each such class meets both bodies.
No body vertex has neighbors in the opposite body, and no job
vertex or new vertex has neighbors in either body. Hence an
unsplit one of these classes prevents completeness to an endpoint
in any other such class. Nor can the two halves of one split be
complete to one another. All body vertices would have to be on
the same side, by the nonedges between the two bodies, and then
the other side would miss them. For an edge to $\C$, if $\C$
is unsplit, each job vertex misses the vertices of that color in a
different job. If $\C$ is split, its neighbors are in classes with
body vertices. This proves the assertion, including any edges of
a job whose endpoints have the same color.

\paragraph{Connections to $\W$.}
Each component within body $i$ has a surviving edge to $\W_i$.
By Observation~\ref{obs:inv} it contains a vertex $v$ of $\R_i$
or $\B_i$ with a nonempty proper neighborhood in $\W_i$.
If $\W_i$ stays together, this is enough. If it is divided,
the class of $v$ was not split. This class contains a vertex of
$\D_{\bar i}$ or $\E_{\bar i}$ missing all of $\W_i$, even in row 3.
So in this case too the edges from $v$ to $\W_i$ survive.

Except when splitting $B$ in row 3, there is an unsplit class
containing all of $R$ or all of $B$. For each vertex of $\W$ the
class contains a nonneighbor, from $\D_i$ or $\E_i$ in the opposite
body. It also contains a vertex complete to the whole of $\W$,
by Observation~\ref{obs:inv} and the joins between children.
Thus all vertices of $\W$ lie in one residual component, even if a
class containing some of them was split. Every job is connected to
that component through a job vertex in the same unsplit class.
The two bodies are connected to it as well. This proves connectivity
of the residual graph on the bodies, jobs and $\W$ in all these
cases.

\paragraph{Removing the new vertices.}
As long as the path $d_0x_0x_1d_1$ is present, all three path edges
survive. For the middle edge use the argument about splitting a class
meeting both bodies. For the outer edges observe that each $x_i$
misses one member of $D$, and if $D$ is split, the class of $x_i$
contains body vertices.

\begin{enumerate}
\item[0.] With the original outputs, the path and $z$ remain attached
to $\W$. When $\W$ is intact, each of $x_0,x_1,z$ has a nonempty
proper neighborhood in it. If $\W$ is split, their unsplit classes
each contain a nonneighbor of every vertex of $\W$. The edge $ez$
therefore has to be removed for disconnection. This forces the
singleton $\{z\}$ to be split off from $B\cup\{z\}$, since $e$
has no other neighbor in that class. Delete $e$.

\item[1.] The same argument applies to the path. To disconnect $z$
one must split $\W$ into exactly $\W_0,\W_1$, since $z$ sees just
$\W_0$ and has no other remaining neighbors. Delete $z$.

\item[2.] The entire path must now be disconnected from $\W$.
If $R\cup X$ is not split, each $x_i$ keeps its edges to
$\W_{\bar i}$. Thus the split is in $R\cup X$ and the part
containing $x_i$ must be complete to $\W_{\bar i}$. The two
vertices $x_i$ cannot be in the same part since their neighborhoods
in $\W$ are complementary. Delete the path. The two parts remaining
are exactly of the form $P_0,P_1$ specified in row 3.

\item[3.] Only the bodies, jobs and $\W$ remain. The preceding
connectivity argument leaves only a split of $B$.
\end{enumerate}
At each step Lemma~\ref{lem:last} guarantees some split giving
disconnection and feasibility for the refined outputs. Restriction
then gives feasibility for the next row.

\paragraph{Reading the two child instances.}
After splitting $B$ in row 3, each $\W_i$ is still internally
connected as a clique within one class. Each body component has a
surviving edge to its own $\W_i$ as proved above. Each job has a
red vertex in some $P_i$ and hence a surviving edge to $\W_i$,
since $\D_{\bar i}\subset P_i$ misses $\W_i$. Thus for disconnection
the two sets $\W_0,\W_1$ must belong to distinct components.
There are exactly two components. Each consists of a child background
and some whole jobs, and in the original graph these vertices induce
precisely the corresponding child instance.

To recover the child outputs we need only one bit. Fix $i$ and
$w\in\W_{\bar i}$. Vertices in the component of $\W_i$ sharing a
refined label agree on adjacency to $w$. Indeed any edge to $w$
crosses components and hence was deleted as part of a complete pair.
Within $R$ this bit is one on $\R_i$ and on red job vertices, and
zero on $\D_i$. Within $B$ it is one on $\B_i$ and on blue job
vertices, and zero on $\E_i$. The classes $\W_i$ and $\C$ are
already separate. Thus the refined labels on this component refine
the desired child outputs. Restrict the feasible expression supplied
by Lemma~\ref{lem:last} to the component and merge labels to obtain
those outputs.
\end{proof}

%% file: packing.tex
\section{Packing items in a tree}\label{sec:packing}
Write $\ell(T)$ for the number of leaves of $T$. A subtree rooted
at a node consists of that node and \emph{all} of its descendants.

\begin{lemma}\label{lem:units}
A collection of $s$ units is feasible at $T$ if and only if
$s\le\ell(T)$. A single item $\itemgraph(s)$ is feasible there if and
only if $s\le\ell(T)$.
\end{lemma}
\begin{proof}
Place at most one unit at each leaf for sufficiency and use
Lemmas~\ref{lem:leaf} and~\ref{lem:combine}. For necessity, if there
are at least two units, the tree cannot be a leaf, by restriction
to two units. Use Lemma~\ref{lem:separate} and induction on the tree.
The assertion for a single item follows by deleting its additional
red vertex in one direction. In the other direction build the
$s$ units, add the extra vertex on the seventh label, join it to
$\C$ and $\W$, and merge it into $\R$.
\end{proof}

\begin{lemma}\label{lem:pack}
A collection of items of sizes $s_1,\dots,s_k$ is feasible at $T$
exactly when one can choose pairwise disjoint rooted subtrees
$T^{(1)},\ldots,T^{(k)}$ with $\ell(T^{(j)})\ge s_j$.
\end{lemma}
\begin{proof}
For sufficiency use Lemma~\ref{lem:units} on the chosen subtrees,
adding the empty background construction on unused subtrees and
combining toward the root. Conversely, when there is just one item
use the whole tree. Two or more items require an internal node by
restriction to a unit from each of two items. Partition the items
by Lemma~\ref{lem:separate} and recurse on the two smaller trees.
\end{proof}

\begin{lemma}\label{lem:numbers}
There is a polynomial reduction from \partprob{} to feasibility of
items at a tree. The collection produced has at least two items.
\end{lemma}
\begin{proof}
Use the strongly NP-complete problem of Garey and Johnson~\cite{GJ}.
There are $3m$ positive integers $a_1,\ldots,a_{3m}$ and a target
$B$ in unary, with $m\ge1$,
\[
                 B/4<a_i<B/2,\qquad \sum_i a_i=mB .
\]
We ask for a partition into triples of sum $B$.

List all triples $i<j<k$ of indices with $a_i+a_j+a_k=B$ and let
$t$ be their number. If $t<m$, no partition exists. Output a
one-leaf tree with two items of size one in this case.
Otherwise build a tree with $t$ designated subtrees, one for each
triple. Start with any full binary tree on $t$ leaves and replace
each leaf by its triple tree as follows.

For a triple of values $a,b,c$, take three element trees of $2a,2b,2c$
leaves. The children of the root of the first have $a$ leaves
each, and likewise for the other two. Below these children use any
full binary trees of the required sizes. Combine the second and third
element trees under a common parent and combine this with the first
element tree. The triple tree has $2B$ leaves (Figure~\ref{fig:triple}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.5cm,y=1cm,
 lab/.style={fill=white,inner sep=2pt,draw=blueink,rounded corners=2pt},
 el/.style={lab,draw=accent,fill=accent!6}]
\node[lab] (r) at (0,0) {$2B$};
\node[el] (a) at (-1.5,-1) {$2a$};
\node[lab] (s) at (1.5,-1) {$2b+2c$};
\node[el] (b) at (.5,-2) {$2b$};
\node[el] (c) at (2.5,-2) {$2c$};
\draw[blueink] (r)--(a) (r)--(s) (s)--(b) (s)--(c);
\foreach \p in {a,b,c}{
  \foreach \sign in {-1,1}{
    \path (\p) ++(\sign*.4,-.9) node (z) {$\p$};
    \draw[accent] (\p)--(z);}}
\end{tikzpicture}
\caption{Numbers of leaves in a triple tree. A packing that uses all
the leaves takes either the root for a single large item or all three
shaded nodes for individual elements.}\label{fig:triple}
\end{figure}

Take the $3m$ items of sizes $2a_i$ and $t-m$ further items of
size $2B$. The sum of sizes is exactly $2Bt$, the number of leaves.
Consequently any packing in Lemma~\ref{lem:pack} covers every leaf
and each chosen subtree has exactly its required size.
Only the triple roots have size $2B$. Only element roots have size
strictly between $B/2$ and $B$. Indeed proper descendants have at
most $a_i<B/2$ leaves and a pair of elements has more than $B$
leaves. Thus exactly $m$ triple trees are used for their three
elements. These give the required partition, assigning equal-valued
items to equal-valued positions in any order. Conversely a partition
specifies $m$ triple trees and the remaining ones take the large
items. This gives a packing.

There are at most $\binom{3m}{3}$ triple trees. The number of
vertices in the graph and the number of nodes of the tree are
$O(1+tB)$, since each node uses a constant number of new vertices
and the sum of item sizes is $2Bt$ in the nontrivial case.
\end{proof}

\begin{observation}\label{obs:eight}
For any tree and collection of jobs one can produce an eight-label
expression with the prescribed outputs in polynomial time.
\end{observation}
\begin{proof}
Construct the background using the empty collection. Build the jobs
separately on the three outputs $\R,\B,\C$, using an additional
label within each item to add the extra red vertex. Take the union
on five background labels and three fresh job labels. Join the red
and blue job labels to $\W$ and merge them into the corresponding
background labels.
\end{proof}

%% file: ordinary.tex
\section{From prescribed outputs to an ordinary graph}\label{sec:ordinary}
Let $H=H(T;\mathcal J)$ for any nonempty collection of jobs.
We will use the items of Lemma~\ref{lem:numbers} for the reduction
and bare units for Corollary~\ref{cor:deletion}. Our aim is to construct an ordinary graph
$G$ such that
\[
              \cw(G)\le7 \quad\Longleftrightarrow\quad
              \mathcal J\text{ is feasible at }T .
\]
The graph $G$ will always have an eight-label expression. We specify
its adjacencies by roles and sets, which impose no conditions on the
labels in a proposed expression.

The idea is to repeat $H$ along an ordered sequence of blocks.
Later blocks distinguish four roles of earlier vertices. Two further
distinctions usually have to be maintained because the most recent
vertices of two roles miss the next clock. This leaves just one
free label. When the ends of a red--blue job edge arrive, at least
one must share an old label. We arrange that this coincidence forces
the clock, the background and the job to arrive together. The main
difficulty is to control the unions at which two labels are free.

\subsection{Blocks and adjacencies}
Use $b=228$ blocks, numbered from 1 to $b$. Each vertex has a role
$\role\in\{1,2,3,4\}$ and a set $S\subseteq\{1,2,4\}$ of roles
that it reads in earlier blocks. Each block contains a copy of $H$.
Here $\W_j$ denotes the entire clock in block $j$, with the
subscript indicating a block instead of a child tree.
In the table we omit the block subscript except
where needed. There is a probe $P(S)$ for each nonempty subset of
$\{1,2,4\}$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Vertices of one block & Role & Set read\\
\midrule
$\R$ of $H$, including red job vertices &1&$\{4\}$\\
$\B$ of $H$, including blue job vertices &2&$\{4\}$\\
$\C$ of $H$ &3&$\varnothing$\\
$\D,\E$ of $H$ &1, 2 respectively&$\varnothing$\\
$\W$ of $H$ &4&$\{1,2\}$\\
\midrule
$y$ &1&$\varnothing$\\
$z^1,z^2,f^1,f^2$ &1&$\{4\}$\\
$h$ &3&$\varnothing$\\
$g$ &2&$\{4\}$\\
$u^1,u^2,u^4$ &1, 2, 4 respectively&$\varnothing$\\
$P(S)$ &3&$S$\\
\bottomrule
\end{tabular}
\end{center}
The \emph{fronts} of block $j$ are the pair $\{f_j^1,f_j^2\}$
and the singleton $\{g_j\}$.
The following rules give all edges.
\begin{enumerate}
\item Keep the copy of $H$. Add the five-cycle
$\cmark_j$ in order $y,z^1,f^1,z^2,f^2,y$ and the edge $hg$.
Join $y,f^1,f^2,h,g$ to every vertex of the clock.
Join $u^4$ to both fronts. There are no other edges within the
block.
\item Between different blocks $i<j$, a vertex $v$ in block $i$
is adjacent to a vertex $v'$ in block $j$ exactly if
$\role(v)\in S(v')$, with one exception. The two fronts of block
$i$ miss the entire clock of block $i+1$.
\end{enumerate}

\begin{lemma}\label{lem:upper}
If the prescribed graph $H$ has a $k$-expression for $k=7$ or $8$,
then $\cw(G)\le k$. Given the expression for $H$ we can produce one
for $G$ in polynomial time.
\end{lemma}
\begin{proof}
Use four base labels, one per role. At the start of a block the
two fronts of the preceding block still have two separate labels
$F,G'$ of roles 1 and 2. All other earlier vertices are on their
base labels. In the first block begin with all labels empty.

\begin{enumerate}
\item Create each probe on a fresh label. Join it to all earlier
classes with roles in its set, including any relevant fronts.
Merge it into base 3.
\item Add the copy of $H$ in one operand. Its outputs
$\D,\E,\C$ go to bases 1, 2, 3 respectively, $\R,\B$ to
$F,G'$, and $\W$ to a fresh label $W$. Join $F,G'$ to base 4
and $W$ to bases 1 and 2. Merge $G'$ into base 2.
\item Add the five-cycle in one operand, with $y$ on base 1,
$z^1,z^2$ on $F$, and $f^1,f^2$ on a fresh label.
Join $F$ to base 4, base 1 to $W$, and the fresh label to
base 4 and $W$. Merge $F$ into base 1.
\item Add $h$ on a fresh label and join it to $W$. Merge $W$
into base 4. Add $g$ on a fresh label, join it to base 4 and
the label of $h$, and merge $h$ into base 3. Add $u^1,u^2,u^4$
on their base labels. Join base 4 to each of the two new fronts.
\end{enumerate}

For the joins in step 2 the old fronts already see all old vertices
of role 4. They are exactly the earlier vertices of roles 1 and 2
that miss the current clock. The two new classes $\D,\E$ see the
clock by Observation~\ref{obs:inv}. Thus the joins remain valid
when repeated in step 3. The last two joins in step 4 give the
fronts their edges to $u^4$ and are redundant on all other pairs.
The new fronts are now ready for the next block. This checks the
edge rules. Outside the separate operands at most seven labels
are used.
\end{proof}

\subsection{Locating an interval}
In an arbitrary seven-label expression call a block \emph{full},
\emph{split} or \emph{absent} at a node if all, some but not all,
or none of its vertices lie below the node.

\begin{lemma}\label{lem:locate}
There are nodes $X$ below $Y$ on one path, a block $I$ full at
$X$, a block $J$ absent at $Y$, and at least four blocks absent at
$X$ and full at $Y$. Every block of the latter kind has index
strictly between $I$ and $J$.
\end{lemma}
\begin{proof}
When a block is full, no earlier block can be absent. Its seven
probes and a vertex of $\C$ have eight different rows on the
three earlier vertices $u^1,u^2,u^4$. Here $\C$ is nonempty
because there is at least one job in each block.

At most $L=56$ blocks are split at any node. For each split block
choose a pair on opposite sides in that block of one of these forms.
\begin{itemize}
\item A probe $P(S)$ and a vertex of some role $a\in S$.
\item A vertex of role 3 other than a probe and one of its
neighbors of role 1 or 2 in the block.
\end{itemize}
Indeed if no pair of the first kind exists, the probe reading
$\{1,2,4\}$ is on the same side as all vertices of those roles.
All other probes are on that side as well. Each remaining vertex
of role 3 has a neighbor as required, by the edge $hg$ or an
edge within a unit.

For the first kind record $a$ and which endpoint is inside.
Two inside endpoints with the same record must have different
labels. Within a block the probe and the chosen vertex are
nonadjacent, whereas the later probe sees the earlier vertex.
For the second kind only record which endpoint is inside. The
pair is adjacent within a block and both possible cross-block
edges are absent. Again the inside endpoints for equal records
have different labels. There are $3\cdot2+2$ records and seven
labels.

All nodes with a full block are comparable by ancestry. Otherwise
two disjoint nodes would each have a full block while one missed
the other's earlier block. Along the resulting path the number
of full blocks increases at a union by at most $L$, including at
the first node with a full block. At most one child can have
a full block, and all newly completed blocks are split in each
child. Take $X$ to be the first node with a full block and $Y$
the first with at least $2L+4$ full blocks. At most $2L$ blocks
are touched at $X$, and at most $4L+3$ at $Y$. As $b=4L+4$
the required blocks exist. Their ordering follows from the first
paragraph.
\end{proof}

We work from $X$ up to $Y$. At a union on the path call the vertices
in the path child \emph{old} and the vertices of the other operand
\emph{arrivals}. An edge between the two is a crossing edge.
The blocks absent at $X$ and full at $Y$ are called \emph{selected}.

We now count labels only on vertices in blocks $I$ through $J-1$.
Throughout the interval, vertices of different roles in these blocks
have different labels. Indeed the still absent probes of $J$
distinguish their roles. Use the representatives
\[
           r_1=u_I^1,\quad r_2=u_I^2,\quad
           r_3=P_I(\{1\}),\quad r_4=u_I^4 .
\]
Their four labels, which may change names along the path, are
called base labels. All other labels are called extra.
Neither front of $J-1$ can share a label with the representative
of its role or with a job vertex of that role in a selected block.
The absent clock of $J$ misses the fronts but sees those other
vertices.

\subsection{The five-cycle and the number of occupied labels}
The \emph{core} for the interval consists of the four representatives,
$f_I^1,g_I$, and, for each $I<i<J$, the clock $\W_i$, the five-cycle
$\cmark_i$, and $h_i,g_i$.
In particular the core omits every job, every vertex of a body
or a leaf outside the clock, and all probes except $r_3$.
We count the labels occupied on this set in the given expression,
even if they also contain other vertices.

Two sequences of core vertices witness the need for extra labels
(Figure~\ref{fig:walks}). Both can require the same label at a clock.
The five-cycle limits how often this can happen. Once a front has
merged into its base too early, we can no longer finish the cycle
while the representatives remain distinguishable.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
  vert/.style={draw=blueink,circle,inner sep=1pt,minimum size=7.6mm},
  witness/.style={draw=blueink,rounded corners=2pt,inner sep=3pt,minimum height=7mm},
  clock/.style={witness,fill=accent!9,draw=accent}]
\foreach \idx/\a/\v/\sig in {0/90/y/01,1/18/z^1/10,2/-54/f^1/11,3/-126/z^2/10,4/162/f^2/11}{
  \node[vert] (c\idx) at (\a:1.28) {$\v$};
  \node[rust] at (\a:1.99) {$\sig$};}
\draw[blueink,thick](c0)--(c1)--(c2)--(c3)--(c4)--(c0);
\node[clock] (wi) at (6,0) {$w_i$};
\node[clock] (wn) at (11.7,0) {$w_{i+1}$};
\foreach \idx/\y/\a/\b/\c in {t/1.1/f^1_{i-1}/z^1_i/f^1_i,b/-1.1/g_{i-1}/h_i/g_i}{
  \node[witness] (a\idx) at (4.1,\y) {$\a$};
  \node[witness] (b\idx) at (7.9,\y) {$\b$};
  \node[witness] (d\idx) at (9.8,\y) {$\c$};
  \foreach \s/\t in {a\idx/wi,wi/b\idx,b\idx/d\idx,d\idx/wn}
     \draw[-{Stealth},thick,blueink] (\s)--(\t);}
\end{tikzpicture}
\caption{Left, the vertices of $\cmark_i$ with their incidences to
$(r_4,w_i)$, where $w_i\in\W_i$. Right, a segment of each sequence
in Lemma~\ref{lem:core}. Arrows indicate the order of the witnesses.
The first absent witness distinguishes its predecessor from the
representative of that predecessor's role.}\label{fig:walks}
\end{figure}

\begin{lemma}[Obstruction to a merger]\label{lem:cycle}
At a point of the interval suppose $w\in\W_i$ is present,
$f_{i-1}^1$ shares the label of $r_1$, and the entire cycle
$\cmark_i$ is still outside. Then at most two of its vertices can
enter during the rest of the interval.
\end{lemma}
\begin{proof}
Suppose some union first brings the count to at least three. Just
before it at least one of $y_i,z_i^1,z_i^2$ is outside, distinguishing
$w$ from $r_4$. So the labels of $w$ and the four representatives
are distinct at the union.

The incidences of the five cycle vertices to $(r_4,w)$ in cyclic
order are
\[
                     01,\quad 10,\quad 11,\quad 10,\quad 11 .
\]
Every arriving cycle vertex needs a label outside those five.
In fact it has role 1 and cannot use the label of $r_1$ because
$r_1r_4$ and $f_{i-1}^1 w$ are absent. Each old cycle vertex also
needs a further label, since it has a still exterior cycle neighbor
just before the union, and $r_1$ misses that neighbor.
There are only two labels left for all present cycle vertices.
If there are two old cycle vertices, they had different rows to
the other three and hence different labels. Arrivals sharing a
label have equal incidences to $(r_4,w)$. An arrival sharing with
an old cycle vertex must be nonadjacent to it. Its neighbors in
$\{r_4,w\}$ must also be neighbors of the old vertex, since the
joins creating these edges act on the whole label.

\begin{itemize}
\item If three cycle vertices are present, their three rows to
the remaining two are distinct, whether the two are adjacent or not.
\item If four are present, the two neighbors of the missing vertex
must be on one label and the two nonneighbors on the other. The
latter two are adjacent. They cannot both be old, cannot be one
old and one arrival, and cannot both be arrivals since adjacent
cycle vertices have different incidences.
\item If all five are present, with no old vertex three incidences
would be needed. With one old vertex it must be the unique $01$
to leave only two incoming incidences. Neither can share with it.
With two old vertices neither can be $01$, since then no arrival
could share with it and the other label would need two incidences.
One old vertex of each of $10,11$ leaves three incidences arriving.
Two old $10$ vertices cannot receive an $11$. With two old $11$
vertices both arriving $10$ vertices must share a label, but each
old $11$ vertex sees one of them.
\end{itemize}
All cases are impossible.
\end{proof}

\begin{lemma}\label{lem:core}
At each point of the interval the core occupies at least six labels
except possibly at points with the following properties.
\begin{enumerate}
\item The core occupies five labels. The one extra core label
contains a vertex of a clock $\W_i$.
\item The vertices $f_{i-1}^1,g_{i-1}$ are on the labels of
$r_1,r_2$, respectively. The cycle $\cmark_i$ and $h_i$ are
absent. If $i>I+1$, then $z_{i-1}^1$ is present on the label of
$r_1$.
\end{enumerate}
All such exceptional points have the same index $i$.
\end{lemma}
\begin{proof}
Assume the core uses at most one extra label. Choose a fixed vertex
$w_j$ of each clock. Walk along each displayed sequence until the
first absent vertex or until the end.
\[
\begin{array}{l}
 f_I^1,\ w_{I+1},\ z_{I+1}^1,\ f_{I+1}^1,\ w_{I+2},\
 z_{I+2}^1,\ f_{I+2}^1,\ \ldots,\ f_{J-1}^1 ,\\
 g_I,\ w_{I+1},\ h_{I+1},\ g_{I+1},\ w_{I+2},\
 h_{I+2},\ g_{I+2},\ \ldots,\ g_{J-1}.
\end{array}
\]
The last present vertex of each walk needs an extra label.
Indeed a front misses the next clock, a clock differs from $r_4$
on the next vertex, and $z_j^1,h_j$ see the next front while
their representatives miss it. The exterior clock of $J$ covers
the end of either sequence.

Thus both walks stop at clocks, the only common role in the two
sequences. If the first stops at $w_i$, the missing $z_i^1$
distinguishes it from every other clock. So the other walk stops
at $w_i$ too. The one extra core label has role 4, giving all
the claimed representative labels. The cycle $\cmark_i$ cannot be
partially present, since a crossing cycle edge would distinguish
its inside endpoint from $r_1$. As $z_i^1$ is absent, the entire
cycle is absent. By Lemma~\ref{lem:cycle} it cannot be completed
in the interval. At any later exceptional point it must therefore
still be absent, and the first walk again stops at $w_i$.
\end{proof}

\subsection{Forcing one copy of the tree and all its jobs}
In each job of every selected block choose the red--blue edge
of one unit. Say that the edge is \emph{completed} at the first
union on the path at which both endpoints are present. This refers
to presence of vertices, regardless of when a join inserts the edge.

\begin{lemma}\label{lem:exception}
There is a selected block in which every chosen edge is completed
at a union with at least six old core labels.
\end{lemma}
\begin{proof}
Call a completion exceptional if there are five old core labels.
The one extra core label then has role 4 by Lemma~\ref{lem:core}.
The two other labels are both needed at that union. If the chosen
edge crosses, neither endpoint label can contain a core vertex,
since the opposite endpoint has no core neighbor of role 1 or 2.
If both endpoints arrive, each sees $r_4$ and hence cannot be on
the base label of its role. Their roles are different. In particular
at such a union every probe of an intervening block then present
must be on the label of $r_3$, the only available role 3 label.

If there are no exceptional completions we are done. Otherwise
consider the first and last unions with one. Let $i$ be the common
index in Lemma~\ref{lem:core}. Immediately before the first union
$\cmark_i$ is wholly absent. At most two of its vertices enter during
the rest of the interval. Use the probes $P_j=P_j(\{1,2\})$ for
$I<j<J$. The first and last exceptional completions may occur at
the same union. We count the labels at the union itself, before
any subsequent mergers.

For a selected block $j\le i-2$, $P_{j+1}$ must already be present
just before the first union. It sees $r_1$ and misses $z_{i-1}^1$,
which shares with $r_1$ by Lemma~\ref{lem:core}. At the union
$P_{j+1}$ shares with $r_3$, so it did so already before the union.
No red or blue job vertex of $j$ can enter from then on, since it
sees $P_{j+1}$ but misses $r_3$. Thus block $j$ has no exceptional
completion.

At the last union with an exceptional completion, every $P_j$ for
$j>i$ is still outside. If present it would share with $r_3$,
although a still absent vertex of $\cmark_i$ sees it and misses
$r_3$. Consequently a chosen edge from such a block completed
by this union has both endpoints off their base labels. The
probe $P_j$ misses them but sees $r_1,r_2$. Two such blocks $j<k$
require different endpoint labels even for equal roles, since
$P_k$ sees the earlier endpoints and misses the later ones.
There are only two labels beyond the five old core labels, so at
most one block after $i$ has an exceptional completion.

At most three blocks can have exceptional completions, namely
$i-1,i$ and at most one later block. Apply Lemma~\ref{lem:locate}.
\end{proof}

\begin{lemma}\label{lem:force}
Suppose a chosen edge of a selected block $j$ is completed at a
union with at least six old core labels. All seven labels are
occupied at this union. The entire
job and every background vertex of the copy of $H$ in block $j$
enter together in the other operand, on the prescribed output
labels up to a permutation.
\end{lemma}
\begin{proof}
A crossing chosen edge needs two labels outside the old core
as in Lemma~\ref{lem:exception}, so both endpoints arrive.
They use two distinct extra labels because they see $r_4$.
At least one shares with an old core vertex $v$. The required
join to $r_4$ implies that $v$ sees $r_4$. By its role and this
adjacency, $v$ is a front vertex or a $z$ vertex. It cannot be
a terminal front in block $J-1$, by the exterior clock of $J$.

In particular $v$ misses an entire clock $\W_k$ with $I<k<J$.
For a front this is the next clock, and for a $z$ vertex it is
its own clock. Each endpoint sees every such clock. Thus every
vertex of $\W_k$ must arrive now. One still outside would distinguish
the endpoint from $v$, and one already present would force a join
hitting $v$.

An arriving clock vertex needs an extra label because it sees
$r_1$ whereas $r_4$ misses $r_1$. Its label is new to the core.
If it contained an old clock vertex, the arriving endpoint sharing
with $v$ would need a join to that old clock vertex, hitting
the missing pair between $v$ and $\W_k$. There are now exactly
three extra labels, one for each endpoint and one for the entire
clock. Both endpoint labels must therefore contain old core vertices.
Each such old vertex misses all of $\W_k$. Indeed the same argument
for its own missed clock puts that entire clock on the one new
label. A join from the old vertex to this label is then impossible.

\paragraph{The job.}
Every occupied label of role 1, 2 or 3 at this union contains an old
core vertex of that role. These core vertices have no neighbors
in the job. If an arriving job vertex has a neighbor in its job,
that neighbor cannot be later, since it would distinguish the
arrival from its old label mate. Nor can it be old, since a
crossing edge would require completeness to the old label mate.
Connectivity puts the entire job in the arriving operand.

\paragraph{The background of block $k$.}
Every background vertex outside $\W_k$ with a nonempty proper
neighborhood in $\W_k$ must arrive now. It cannot be later,
since all clock vertices share one label. It cannot be old,
since its only possible labels are the base of its role, which
sees the entire clock, and the extra label of that role, whose
old core vertex misses the entire clock. Old vertices on the
same label had to agree on this still exterior clock.

Each component of the background outside $\W_k$ contains such
a vertex by Observation~\ref{obs:inv}. The same neighbor argument
as for the job puts the entire background in the arriving operand.
Indeed none of the old core vertices of roles 1, 2 or 3 has any
neighbor there. In particular the role 3 representative is a
probe of the earlier block $I$.

\paragraph{Outputs and block index.}
All vertices of $\R,\B$ in this background and all red and blue
job vertices see $r_4$ and must therefore use the extra labels
of their roles. Vertices of $\D,\E$ miss $r_4$, so cannot use the
same labels as the arriving endpoints. They go to their base
labels. The color $\C$ uses the label of $r_3$.

If $k\ne j$, the probe $P_{\max\{k,j\}}(\{1,2\})$ sees exactly
one of the arriving red endpoint and the arriving background
vertices in $\R$ of block $k$. It cannot be later since they
share a label. If old, it would already share with $r_3$ and
disagree with it on a still exterior arrival. If arriving, it
would require a join to $r_1$ on the label of $r_3$, impossible
since $r_3r_1$ is absent. Thus $k=j$.
\end{proof}

%% file: consequences.tex
\section{The threshold and its consequences}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:main}]
First let $k=7$. Take the selected block from
Lemma~\ref{lem:exception}. By Lemma~\ref{lem:force} each item in
that block enters at the union bringing in its entire clock.
Since the clock is nonempty, this is the same union for every
item. Restrict its arriving operand to the copy of $H$ and apply
Observation~\ref{obs:labels} to complete the induced graph while
preserving the labels. These give exactly the six prescribed
outputs. Lemmas~\ref{lem:pack} and~\ref{lem:numbers} now give a
solution of the numerical instance. Conversely a solution yields a
packing and hence, by Lemmas~\ref{lem:pack} and~\ref{lem:upper}, a
seven-label expression. In fact every yes-instance produced has
width exactly seven, since Lemma~\ref{lem:force} requires seven
occupied labels in any such expression.

The graph has $228(|V(H)|+17)$ vertices. The tree and the items
can be generated in polynomial time by Lemma~\ref{lem:numbers}.
The construction of $H$ specifies each edge by joins of explicitly
listed sets. For vertices in different blocks we need only their
indices, roles, sets read and membership in the fronts and clocks.
Thus the adjacency matrix can be written in polynomial time.
By Observation~\ref{obs:eight} and Lemma~\ref{lem:upper} we can
supply an eight-label expression in polynomial time on every input.

To pass to larger bounds, let $L(G)$ consist of two disjoint copies
of $G$ with a new private leaf at each copy vertex and one further
vertex adjacent to all copy vertices and to no leaves. Szeider's
lift~\cite[Proposition~4(a)]{S} gives, for $q\ge2$,
\[
                \cw(L(G))\le q+1\quad\Longleftrightarrow\quad
                \cw(G)\le q .
\]
A supplied $(q+1)$-expression also yields a $(q+2)$-expression for
the lift. In each copy replace every vertex creation by the creation
of that vertex and its leaf joined by an edge. Use the extra label
for all leaves, leaving it untouched by the original operations.
After building both copies, merge the copy vertices onto one label
and add the common neighbor on a third label. For fixed $k$, iterating
$k-7$ times preserves polynomial time, since one step takes the
order from $n$ to $4n+1$ and increases expression size by at most
a constant factor.

Finally, for each fixed $k$, Observation~\ref{obs:labels} gives
certificates with $O_k(n)$ operations. Each binary union requires
at most $\binom{k}{2}$ joins and one map on the labels, and maps
can be implemented as described in Section~\ref{sec:prelim}.
Expressions can be evaluated and checked against the graph in
polynomial time. The same holds for any supplied wider expression.
This proves NP-completeness in both input models.
\end{proof}

\subsection{Failure of the deletion rule at seven}

\begin{corollary}\label{cor:deletion}
For every $s\ge1$ there is a graph of clique-width eight containing
$s+1$ pairwise disjoint induced three-vertex paths with no edges
between them. Corresponding vertices of the paths have identical
neighborhoods outside their union. Deleting any one of the paths
reduces the clique-width to at most seven.
\end{corollary}
\begin{proof}
Fix a tree with $s$ leaves. Use the ordinary graph construction
with $s$ units in each block, taking a bare unit as a job.
Lemma~\ref{lem:units} and the construction in Lemma~\ref{lem:upper}
give a seven-label expression. Now add one unit to each block,
one block at a time, following the same adjacency rules. Each new
graph contains its predecessor as an induced subgraph. All these
graphs admit eight-label expressions by Observation~\ref{obs:eight}
and Lemma~\ref{lem:upper}.
The construction of Lemma~\ref{lem:upper} works with different
collections in different blocks.

The last graph has no seven-label expression. Indeed, applying
Lemmas~\ref{lem:exception} and~\ref{lem:force} as in the proof of
Theorem~\ref{th:main} would give a block in which all $s+1$ units
are feasible together, contrary
to Lemma~\ref{lem:units}. Take the first graph of width eight in
the sequence and the paths in the block just enlarged. Corresponding
vertices see the outside identically, so any permutation of these
paths extends to an automorphism. Deleting any one gives a graph
isomorphic to the preceding graph.
\end{proof}

Give the paths types according to their neighborhoods outside the
family, take $H=0$ and use the ordinary recognition instance with
full lists. These paths satisfy the three conclusions of
Lemma~\ref{arms}. They are isomorphic even with their types, so
their profiles agree for every test of Section~\ref{sec:tests}.
Corollary~\ref{cor:deletion} therefore rules out a seven-label
version of Lemma~\ref{insert} with any constant $N$.

\subsection{Three interface colors suffice for infinite index}

Szeider~\cite[Theorem~5]{S} proves infinite index for
$k\ge7$ and $\ell\ge 3\cdot 2^{k-6}-2$. The paths in
Corollary~\ref{cor:deletion} reduce the number of interface colors.
One of their colors has no neighbors outside, which also saves
colors when passing to larger bounds. Kwon and Lee~\cite[Theorem~1.3]{KL}
prove a stronger bound for every fixed $k\ge7$. With just three
interface colors, graphs on at most $m$ vertices represent
$2^{\Theta(m)}$ equivalence classes. At $k=7$ our proof gives a
particularly simple family of representatives, disjoint unions
of identically colored three-vertex paths.

\begin{corollary}\label{cor:index}
For every $k\ge7$ and every $\ell\ge 3\cdot 2^{k-7}$,
$\mathrm{FI}(k,\ell)$ fails. In particular $\mathrm{FI}(7,3)$ fails.
\end{corollary}
\begin{proof}
For $n\ge1$ let $A_n$ be the disjoint union of $n$ copies of the
path $r\,b\,c$, colored by position with three interface colors.
For each $s\ge1$ take the graph of Corollary~\ref{cor:deletion}.
Remove the $s+1$ designated paths and use the remaining graph as
a completion $D_s$. For each color prescribe the outside neighborhood
of the corresponding vertex on any removed path. This is well-defined
by the corollary. Moreover the color of $c$ has empty outside
neighborhood. Within the block $c$ sees only $b$, and between
blocks it reads no roles and has role~3, which no vertex reads.

Write $D[A]$ for the uncolored graph resulting from completion.
We have
\[
                  \cw(D_s[A_n])\le7 \quad\Longleftrightarrow\quad n\le s .
\]
Indeed $s$ paths give the preceding graph in the construction and
$s+1$ paths give the first graph of width eight. All other cases
follow by restriction. Thus $D_s$ distinguishes $A_s$ from every
$A_n$ with $n>s$.

We preserve this family of inequalities under the lift $L$ used
in Theorem~\ref{th:main}. Suppose we have $\ell$ interface colors
and one distinguished color has empty neighborhood in every
completion of the family. To form $A'$ take two copies of $A$,
give each copy vertex a private leaf, and add the common neighbor
of the copy vertices. Use a separate color in each copy for each
of the $\ell-1$ other colors. Use one color for all private leaves in $A'$ and
the distinguished vertices of both copies. Give the common neighbor its own color.

For $D'$ take two copies of the graph of $D$ with private leaves
on their vertices. Each copy-specific color reads its former
neighborhood in the corresponding copy of $D$. The common neighbor
sees all original vertices of both copies of $D$, and the shared
color sees nothing outside. No color sees the new leaves of $D'$.
Consequently $D'[A']$ is exactly $L(D[A])$. We have used
$2(\ell-1)+2=2\ell$ colors and retained a color with empty outside
neighborhood. The lift raises the bound by one, so iteration proves
the claim. Extra interface colors can be left unused.
\end{proof}

This leaves the question of $\mathrm{FI}(7,2)$ from~\cite{S}.
In our example, although the endpoints of color $\C$ have no
outside neighbors, the probes can still distinguish the red and
blue vertices of the paths.